\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={The bulk alternating six-arm exponent of critical FK-Ising and an interior three-curve estimate for multiple SLE},pdfauthor={Yan Ru Pei},pdfkeywords={FK-Ising, random-cluster model, alternating arm exponents, multiple SLE, Green's function, pure partition functions, arm separation}}
\newtheorem{mainthm}{Theorem}

\newtheorem{mainprop}[mainthm]{Proposition}
\newtheorem{maincor}{Corollary}[mainthm]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\D}{\mathbb D}
\newcommand{\HH}{\mathbb H}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\SLE}{\mathrm{SLE}}
\newcommand{\X}{\mathcal X}
\newcommand{\fX}{\mathfrak X}
\newcommand{\cR}{\mathcal R}
\newcommand{\cA}{\mathcal A}
\newcommand{\cL}{\mathcal L}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\Ann}{\mathrm{Ann}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\modu}{\operatorname{mod}}
\newcommand{\diam}{\operatorname{diam}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\ws}{\mathrm{in}}
\newcommand{\wo}{\mathrm{out}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{The bulk alternating six-arm exponent of critical FK-Ising\\and an interior three-curve estimate for multiple SLE}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{November 20, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that the bulk alternating six-arm exponent of critical FK-Ising on the square lattice is \(10/3\): the probability that the annulus of radii \(r<R\) is crossed by six disjoint paths, alternately primal-open and dual-open, is \((r/R)^{10/3+o(1)}\). The lower bound is a special case of our earlier work (Theorem~1.4 of our Zenodo deposit on mixing-rate and thermal exponents). For the upper bound we join separated arms to six alternating wired and free boundary arcs of a disc and connect the three primal arms to one another near the centre. This connection fixes the pairing of the six boundary marks by the three exploration interfaces, so the upper bound reduces to an interior estimate for the global three-curve \(\SLE_{16/3}\) in which no curve separates the other two. The lattice part also uses Section~3 of our four-arm paper, another Zenodo deposit. Neither deposit has been peer reviewed.

We prove this estimate for every \(\kappa\in(4,8)\): the probability that all three curves of the global \(3\)-\(\SLE_\kappa\) in the unit disc come within distance \(r\) of the centre is at most \(C_\delta\,G(z)^{1-\delta}r^{\alpha_6-\delta}\) for small \(r\), where \(\alpha_6=(16-\kappa)(\kappa+8)/(8\kappa)\) and \(G\) is a bounded function of the six marks \(z\), comparable to an explicit product of chord lengths. The proof combines a one-curve martingale built from the pure partition function, a H\"older iteration, and an estimate showing that a chordal \(\SLE_\kappa\) attached to a short free boundary arc stays near that arc, uniformly in the rest of the domain.
\end{abstract}
\section{Introduction}\label{sec:intro}

\subsection{Six alternating arms}

Let \(\Lambda_r=[-r,r]^2\), read as a set of vertices of \(\Z^2\) or as a closed square according to context, and let \(\Ann(r,R)=\Lambda_R\setminus\Lambda_r\). Let \(\phi\) be the critical infinite-volume FK-Ising measure on \(\Z^2\), that is, the random-cluster measure with cluster weight \(q=2\) and edge parameter \(p_c(2)=\sqrt2/(1+\sqrt2)\). An open dual edge is the dual of a closed primal edge. For integers \(0<r<R\), let \(A_6(r,R)\) be the event that six disjoint paths cross \(\Ann(r,R)\) from its inner to its outer boundary, indexed counterclockwise, with the odd ones primal-open and the even ones dual-open. Dual paths use the corresponding dual boundaries. Set \(\pi_6(r,R)=\phi[A_6(r,R)]\). The usual conventions for arms (lattice paths between the two boundaries \cite{dmt,cdch}, or paths of cells \cite{gmm}) differ by a bounded change of the radii. Such shifts are absorbed by monotonicity and quasi-multiplicativity, and we suppress them.

\begin{mainthm}[Six-arm exponent]\label{thm:A}
Let \(r_6\) be a fixed microscopic threshold for six arms, as in \cite[Section~6]{dmt}. For every \(u>0\) there is \(T_u<\infty\) such that for all integers \(R>r\ge r_6\) with \(R/r\ge T_u\),
\[
 (r/R)^{10/3+u}\le\pi_6(r,R)\le(r/R)^{10/3-u}.
\]
In particular, \(\log\pi_6(r,R)/\log(r/R)\) converges to \(10/3\) as \(R/r\to\infty\), uniformly over these inner radii.
\end{mainthm}

For \(\kappa\in(4,8)\) and \(j\ge1\) write \(\alpha_{2j}(\kappa)=(16j^2-(\kappa-4)^2)/(8\kappa)\). FK-Ising corresponds to \(\kappa=16/3\), and \(\alpha_6(16/3)=10/3\), \(\alpha_4(16/3)=35/24\). Wu's published theorem states the value \(\alpha_{2j}(16/3)\) of the alternating \(2j\)-arm exponent of FK-Ising for every \(j\), in particular \(10/3\) for six arms \cite[Theorems~3--4, equation~(8)]{wu}. Its proof uses chordal \(\SLE\) estimates on repeated returns of a single curve \cite[Proposition~3]{wu}. Gao, Nolin and Qian identified a gap in the argument for the interior upper estimates used there \cite[Section~1.1 and Remark~6.3]{gnq}. Their four-arm bound treats \(8/3<\kappa\le4\), whereas FK-Ising has \(\kappa=16/3\).

The lower bound in Theorem~\ref{thm:A} is the case \(j=3\) of \cite[Theorem~1.4]{thermal}. That proof uses chordal convergence of the FK-Ising interface and only the lower half of Wu's estimate \cite[Proposition~3, equation~(20)]{wu}. The new part of Theorem~\ref{thm:A} is the upper bound. In previous work \cite{fourarm} we proved the four-arm case, \(\pi_4(r,R)=(r/R)^{35/24+o(1)}\), by forcing two FK exploration interfaces to approach the centre and applying Zhan's two-curve estimate \cite[Theorem~1.1]{zhan}. Two new difficulties arise for six arms. First, three interfaces can pair six boundary marks in five planar ways, and a continuum bound would be needed for every pairing the lattice configuration can produce. Second, Zhan's estimate concerns two curves, and the available estimates for more curves \cite{fwy} require \(\kappa\le4\).

We resolve the first difficulty on the lattice. As in \cite{fourarm}, the six arms are joined to six alternating wired and free arcs of the boundary of a large disc. In addition, the three primal arms are joined to one another near the centre. The three wired arcs are then connected inside the domain, and this forces every interface to join the two endpoints of a free arc (Lemma~\ref{lem:pattern}). The six-arm upper bound thereby reduces to an interior estimate for the global three-curve \(\SLE_{16/3}\) with this single pairing, at one interior point and for one choice of the six marks (Proposition~\ref{prop:reduction}). The arms are separated using the arm-separation theorem of Gassmann, Manolescu and Mohanarangan \cite[Theorem~8]{gmm}. The second difficulty is resolved in the continuum by Theorem~\ref{thm:B}.

\subsection{An interior estimate for three curves}\label{sec:intro-B}

Fix \(\kappa\in(4,8)\) and put
\[
 h=\frac{6-\kappa}{2\kappa},\qquad
 \alpha_6=\alpha_6(\kappa)=\frac{144-(\kappa-4)^2}{8\kappa}=\frac{(16-\kappa)(\kappa+8)}{8\kappa}.
\]
Let \(\X\) be the set of six-tuples \(z=(a_1,b_1,a_2,b_2,a_3,b_3)\) of distinct points of \(\partial\D\) in counterclockwise order. The \emph{free arcs} are the open arcs \(I_k=(a_k,b_k)\), counterclockwise from \(a_k\) to \(b_k\), and the \emph{wired arcs} are the arcs \((b_k,a_{k+1})\), with indices modulo~\(3\). Let \(m(z)\) be the smallest of the three arc lengths \(|I_k|\). Let \(\alpha=\{\{a_1,b_1\},\{a_2,b_2\},\{a_3,b_3\}\}\). No link of \(\alpha\) separates the other two.

The global \(3\)-\(\SLE_\kappa\) in \((\D;z)\) associated with \(\alpha\) is a probability measure \(\PP_z\) on triples of curves \((\eta_1,\eta_2,\eta_3)\) in the space \(X^\alpha_0(\D;z)\) of \cite[(3.3)]{flpw}, with \(\eta_k\) joining \(a_k\) to \(b_k\), such that for each \(k\) the conditional law of \(\eta_k\) given the other two curves is the chordal \(\SLE_\kappa\) from \(a_k\) to \(b_k\) in the component of the complement of those curves that has \(a_k\) and \(b_k\) on its boundary \cite[Definition~3.1]{flpw}. It exists and is unique \cite[Theorem~3.2(1)]{flpw}. At \(\kappa=16/3\) it is the scaling limit of the FK-Ising interfaces conditioned on their pairing \cite[Proposition~1.4]{bpw}. Let
\[
 f(z,r)=\PP_z\bigl[\eta_k\cap\overline B(0,r)\ne\emptyset,\ k=1,2,3\bigr].
\]
The dependence on the marks is described by the pure partition function \(Z_\alpha\) of \(\alpha\) \cite[Definition~1.9 and Theorem~1.10]{flpw}. It is a positive function on \(\fX_6=\{x\in\R^6:x_1<\dots<x_6\}\), the member indexed by \(\alpha\) of the unique collection of positive functions that satisfy the null-vector equations (PDE), M\"obius covariance with weight \(h\) (COV), a power-law bound (PLB) and the recursive asymptotics (ASY) of \cite{flpw}. The points \(x_1,\dots,x_6\) play the roles of \(a_1,b_1,\dots,a_3,b_3\). Write \(\sin_2x=\sin(x/2)\), and similarly \(\cot_2\) and \(\csc_2\). For \(z=(e^{i\theta_1},\dots,e^{i\theta_6})\in\X\) with \(\theta_1<\dots<\theta_6<\theta_1+2\pi\), set
\begin{equation}\label{eq:G}
\begin{gathered}
 Z^\circ_\alpha(\theta)=\prod_{j=1}^6|\varphi'(e^{i\theta_j})|^{h}\,Z_\alpha\bigl(\varphi(e^{i\theta_1}),\dots,\varphi(e^{i\theta_6})\bigr),\\
 Z_6(\theta)=\prod_{1\le i<j\le6}|\sin_2(\theta_i-\theta_j)|^{2/\kappa},\qquad
 G(z)=\frac{Z_6(\theta)}{Z^\circ_\alpha(\theta)},
\end{gathered}
\end{equation}
where \(\varphi:\D\to\HH\) is a M\"obius map with \(\varphi(e^{i\theta_1})<\dots<\varphi(e^{i\theta_6})\). By (COV) the choice of \(\varphi\) does not matter. The function \(G\) is positive and smooth on \(\X\).

\begin{mainthm}[Three-curve interior bound]\label{thm:B}
Let \(\kappa\in(4,8)\). For every \(\delta>0\) there are \(C_\delta<\infty\) and \(r_\delta>0\), depending only on \(\kappa\) and \(\delta\), such that
\[
 f(z,r)\le C_\delta\,G(z)^{1-\delta}\,r^{\alpha_6-\delta}
 \qquad\text{for all }z\in\X\text{ and }0<r\le r_\delta .
\]
Moreover, \(\sup_{\X}G<\infty\).
\end{mainthm}

The function \(G\) is explicit up to constants. By Lemma~\ref{lem:G}, there are \(0<c_G\le C_G<\infty\) depending only on \(\kappa\) such that
\begin{equation}\label{eq:Pi}
 c_G\,\Pi(z)\le G(z)\le C_G\,\Pi(z),\qquad
 \Pi(z)=\prod_{k=1}^3|a_k-b_k|^{\frac{8-\kappa}\kappa}\prod_{1\le j<k\le3}\bigl(|a_j-a_k|\,|b_j-b_k|\bigr)^{\frac4\kappa}.
\end{equation}
So the bound of Theorem~\ref{thm:B} may be written with \(C_G^{1-\delta}\Pi(z)^{1-\delta}\) in place of \(G(z)^{1-\delta}\). The function \(G\) tends to zero only when a free arc closes. It stays bounded below when a wired arc closes, that is, when a target \(b_k\) approaches the next starting point \(a_{k+1}\). For two curves, the corresponding function appears in Zhan's martingale \cite[(3.35)--(3.36)]{zhan}.

\begin{maincor}[All marks]\label{cor:B1}
Let \(\kappa\in(4,8)\). For every \(\delta>0\) there is \(C'_\delta<\infty\) such that for every \(z\in\X\) and every \(\varepsilon\in(0,1)\),
\[
 \PP_z\bigl[\eta_k\cap\overline B(0,\varepsilon)\ne\emptyset,\ k=1,2,3\bigr]\le C'_\delta\,\varepsilon^{\alpha_6-\delta}.
\]
\end{maincor}

\begin{maincor}[General domains]\label{cor:B2}
Let \(\kappa\in(4,8)\). Let \(D\) be a simply connected domain with locally connected boundary, let \(a_1,b_1,a_2,b_2,a_3,b_3\) be six distinct boundary points (prime ends) of \(D\) in counterclockwise order, and let \(z_0\in D\). For the global \(3\)-\(\SLE_\kappa\) in \(D\) with \(\eta_k\) joining \(a_k\) to \(b_k\), and for every \(\delta>0\),
\[
 \PP\bigl[\dist(z_0,\eta_k)\le r,\ k=1,2,3\bigr]\le C'_\delta\Bigl(\frac r{\dist(z_0,\partial D)}\Bigr)^{\alpha_6-\delta},
 \qquad 0<r<\dist(z_0,\partial D),
\]
with the constant \(C'_\delta\) of Corollary~\ref{cor:B1}.
\end{maincor}

For two curves, Zhan proved the existence of the interior Green's function of the global \(2\)-\(\SLE_\kappa\) for all \(\kappa\in(0,8)\), with exponent \(\alpha_4(\kappa)=(12-\kappa)(\kappa+4)/(8\kappa)\), together with an upper bound whose constant depends only on \(\kappa\), uniformly in the domain \cite[Theorem~1.1 and (1.3)]{zhan}. He remarked that the technique applies to \(n\ge3\) curves when no curve separates two others, once the marginal law of each curve is explicit, which was then known only for \(\kappa=2\) and \(\kappa=4\) \cite[p.~5]{zhan}. For \(\kappa\le4\), Feng, Wu and Yang obtained the asymptotics of the probability that all \(N\) curves of a global multiple \(\SLE_\kappa\) approach an interior point, for every link pattern, with exponent \((16N^2-(\kappa-4)^2)/(8\kappa)\) \cite[Theorem~1.2 and (1.8)]{fwy}. At \(N=3\) this is \(\alpha_6\). They state that their tools are available only for \(\kappa\le4\) \cite[pp.~6--7]{fwy}. Theorem~\ref{thm:B} gives the three-curve upper bound for \(\kappa\in(4,8)\), with an arbitrarily small loss in the exponent and with constants independent of the marks. It gives neither a lower bound, nor the sharp power, nor a Green's function limit. The new results of this paper are the upper bound in Theorem~\ref{thm:A}, Theorem~\ref{thm:B} with its corollaries, and Proposition~\ref{prop:C}.

The proof of Theorem~\ref{thm:B} follows Zhan's two-curve proof in its first steps and replaces the later ones. By the work of Feng, Liu, Peltola and Wu, the marginal law of each curve of the global \(3\)-\(\SLE_\kappa\) is the Loewner chain driven by \(Z_\alpha\) \cite[Theorem~3.2(2)]{flpw}; Lemma~\ref{lem:L} checks this up to the lifetime of the curve. In radial coordinates seen from \(0\), the process \(e^{\alpha_6t}G\) is then a local martingale along any one curve (Lemma~\ref{lem:M}). This is the three-curve form of Zhan's two-curve martingale \cite[(3.36)]{zhan}. We stop the three curves one after another at their first visits to a small circle. These are stopping times for one curve at a time, so no multi-parameter martingale theory and no common time parametrization are needed (Proposition~\ref{prop:S}). To turn the resulting bound on the stopped configuration into a bound on \(f\), we use the lower bound \(G\ge c\,m(z)^{p}\), which comes from Zhan's trivariate formula for \(Z_\alpha\) \cite[Corollary~6.14]{zhan26} (Lemma~\ref{lem:G}), and the a priori bound \(f(z,r)\le C\,m(z)^{\theta_0}\) (Lemma~\ref{lem:AP}), which comes from Proposition~\ref{prop:C} below. A H\"older iteration then improves the exponent of \(r\) from \(0\) to \(\alpha_6-\delta\). It carries a power of \(G(z)\) along, so the constant does not depend on the marks.

\subsection{Chordal SLE attached to a short free arc}

The a priori estimate rests on the following confinement bound for a single chordal \(\SLE_\kappa\), which may be of independent interest.

\begin{mainprop}[Confinement near a short free arc]\label{prop:C}
Let \(\kappa\in(4,8)\) and \(\theta_0=(1-\kappa/8)/(12\pi^2)\). There is \(C_4<\infty\) depending only on \(\kappa\) with the following property. Let \(D\subset\D\) be a simply connected domain with locally connected boundary, and let \(I\subset\partial\D\) be an open arc with endpoints \(a,b\) such that every point of \(I\) has a neighbourhood in which \(D\) and \(\D\) coincide. Suppose that \(I\subset\overline B(a,d)\). Let \(\eta\) be a chordal \(\SLE_\kappa\) in \(D\) from \(a\) to \(b\), the prime ends at the two ends of \(I\). Then for all \(R>d\),
\[
 \PP\bigl[\eta\cap(D\setminus B(a,R))\ne\emptyset\bigr]\le C_4\Bigl(\frac dR\Bigr)^{\theta_0}.
\]
\end{mainprop}

The hypothesis is local. The domain \(D\) needs to coincide with \(\D\) only near \(I\), and the bound does not depend on \(D\) otherwise. We apply it with \(D\) the domain left to one curve of the multiple \(\SLE\) by the other two, whose boundary away from \(I\) is rough. The proof (Section~\ref{sec:confinement}) bounds the modulus of the family of curves that join \(I\) to the far region, converts small modulus into small Hausdorff content in logarithmic coordinates by Frostman's lemma, and sums the one-point estimates of Beffara \cite[Proposition~4]{beffara} and Alberts--Kozdron \cite[Proposition~3.1 and Corollary~5.1]{ak} over a cover. We did not try to optimize \(\theta_0\).

\subsection{More curves}

Only one step of the proof of Theorem~\ref{thm:B} uses \(N=3\) curves: the lower bound \(G\ge c\,m(z)^{p}\) of Lemma~\ref{lem:G}, which rests on Zhan's formula for \(Z_\alpha\). For \(N\) curves with consecutive pairing, the same proof bounds the probability that all \(N\) curves meet \(\overline B(0,r)\) by \(C_\delta(z)\,r^{\alpha_{2N}-\delta}\), provided that the pure partition function vanishes at rate \(2/\kappa\) in the length of every wired arc, uniformly (Remark~\ref{rem:N} in Section~\ref{sec:more-curves}). We know this only for \(N=2,3\). An analogue of Theorem~\ref{thm:A} for \(2j\) arms with \(j\ge4\) would also need an extension of the attachment lemma of Section~\ref{sec:attachment} to \(2j\) arcs.

\subsection{Inputs}\label{sec:inputs}

Besides classical results, the proofs use the following recent preprints, which, to our knowledge, have not been refereed. We use their statements as printed, at the versions and locators given, and do not reprove them.
\begin{itemize}
\item Gassmann, Manolescu and Mohanarangan, arXiv:2611.26458v1 \cite{gmm}: arm separation for critical FK percolation, Theorem~8 (p.~19) with Definition~7 and Section~5.2. Its proof uses Lemma~10 (p.~20), for which a proof sketch is given. It is used for the attachment lemma (Lemma~\ref{lem:E6}). Remark~\ref{rem:li} describes an alternative route through Li's fenced separation lemma \cite[Appendix~D, Lemma~D.1]{li}, which we have not written out.
\item Feng, Liu, Peltola and Wu, arXiv:2406.06522v3 \cite{flpw}: existence and uniqueness of the pure partition functions (Definition~1.9 and Theorem~1.10) and of the global multiple \(\SLE_\kappa\) for \(\kappa\in(0,8)\), and the marginal law of each curve (Definition~3.1 and Theorem~3.2, with the proof on p.~66); also Lemma~2.11, Lemma~4.9 and Definition~3.4.
\item Zhan, arXiv:2606.14038v2 \cite{zhan26}: the trivariate formula for the pure partition function of a neighbour pattern. We use Corollary~6.14, with Theorem~2.1(ii)--(iv) and Theorems~6.1 and~6.13: the function defined by (2.24) from Zhan's function \(F\) satisfies (PDE), (COV) and (ASY), and \(F\) extends continuously to \([0,1]^3\) and is positive on its boundary. We also use the two-link formula (2.4). The symmetry of \(F\) (Theorem~3.9(i)) serves only as an independent check in Lemma~\ref{lem:relabel}.
\end{itemize}
Two further inputs are our own earlier deposits, which have not been refereed either. The lower bound in Theorem~\ref{thm:A} is \cite[Theorem~1.4]{thermal}, and Sections~\ref{sec:reduction} and~\ref{sec:attachment} refer to \cite[Section~3]{fourarm} for the medial resolution, the terminal quadrilaterals and the interface argument.

We also use Zhan's uniqueness theorem for multiple \(\SLE_\kappa\) in domains with locally connected boundary and his positivity statement for chordal \(\SLE_\kappa\) in subdomains \cite[Theorem~4.2 and Proposition~2.1]{zhan23}. Theorem, proposition and page numbers for \cite{zhan23} refer to the arXiv version arXiv:2308.13886v1.

The classical inputs are the crossing, mixing and quasi-multiplicativity estimates of Duminil-Copin, Manolescu and Tassion \cite{dmt} (at \(q=2\) also Chelkak, Duminil-Copin and Hongler \cite{cdch}), the flower domains of Duminil-Copin and Manolescu \cite{dcm}, the convergence of FK-Ising interfaces given their pairing due to Beffara, Peltola and Wu \cite{bpw}, chordal convergence \cite{cdhks}, the coordinate changes of Schramm and Wilson \cite{sw}, the one-point estimates of Beffara \cite{beffara} and Alberts--Kozdron \cite{ak}, Frostman's lemma \cite[Theorem~8.8]{mattila}, and elementary properties of the modulus of curve families \cite[Chapter~4]{ahlfors}, \cite[Sections~6--7]{vaisala}. We also use standard properties of chordal \(\SLE_\kappa\) (the domain Markov property, reflection symmetry, and that for \(\kappa<8\) it does not return to its starting point), and the theorems of Koebe, Schwarz, Carath\'eodory, Torhorst, and F.~and M.~Riesz.

\subsection{Organization}

Section~\ref{sec:reduction} proves Theorem~\ref{thm:A} from Theorem~\ref{thm:B} and the attachment lemma. Section~\ref{sec:thmB} proves Theorem~\ref{thm:B} and its corollaries from four ingredients, which are proved in Sections~\ref{sec:martingale}--\ref{sec:confinement}: the local martingale (Section~\ref{sec:martingale}), stopping the curves at a circle (Section~\ref{sec:stopping}), bounds on \(G\) (Section~\ref{sec:partition}), and the a priori estimate with Proposition~\ref{prop:C} (Section~\ref{sec:confinement}). Section~\ref{sec:attachment} proves the attachment lemma.

\section{From six arms to three curves}\label{sec:reduction}

\subsection{The domain and the pairing}

Fix six distinct points \(x_1,\dots,x_6\) of \(\partial\D\) in counterclockwise order, the convention of \cite{bpw}. Write \(A_k=(x_kx_{k+1})\) for the counterclockwise boundary arc from \(x_k\) to \(x_{k+1}\), with indices modulo~\(6\). Let \(D_N\) be a square-lattice approximation of \(N\D\) with six marks on the medial lattice, a discrete polygon in the sense of \cite[Section~4.2]{bpw}, such that the rescaled polygons \((N^{-1}D_N;N^{-1}x_{1,N},\dots,N^{-1}x_{6,N})\) converge to \((\D;x_1,\dots,x_6)\) in the Carath\'eodory sense \cite[Definition~4.1]{bpw}. We keep the notation \(A_k\) for the corresponding discrete arcs. Let \(\phi_{D_N}\) be the critical FK-Ising measure on \(D_N\) with wired boundary conditions on \(A_1,A_3,A_5\) and free boundary conditions on \(A_2,A_4,A_6\). This is the alternating convention of \cite[equation~(1.2)]{bpw}, with the wired arcs primal and the free arcs dual. That convention does not say whether the three wired arcs are wired to one another outside \(D_N\). All bounds below are uniform in this choice, and by Remark~\ref{rem:converse} the conditional laws we use do not depend on it.

Three exploration interfaces join the six marks in pairs \cite[p.~4]{bpw}. Write \(\vartheta_N\) for their link pattern, and let
\[
 \alpha^*=\{\{x_2,x_3\},\{x_4,x_5\},\{x_6,x_1\}\}.
\]
In \(\alpha^*\) every interface joins the two endpoints of a free arc. In the labels of \cite{bpw}, \(\alpha^*\) is the pattern \(\{\{1,6\},\allowbreak\{2,3\},\allowbreak\{4,5\}\}\). In the notation of Section~\ref{sec:intro-B}, \((a_1,b_1,a_2,b_2,a_3,b_3)=(x_2,x_3,x_4,x_5,x_6,x_1)\) and \(\alpha^*=\alpha\). Of the five planar link patterns of six points, two are neighbour patterns, \(\alpha^*\) and \(\{\{x_1,x_2\},\{x_3,x_4\},\{x_5,x_6\}\}\), and in the other three one link separates the other two \cite[p.~6]{zhan26}. Relabelling the marks by one step exchanges the two neighbour patterns, so as a statement about \(\SLE\) there is a single non-separating pattern.

\begin{lemma}[Pattern forcing]\label{lem:pattern}
If \(A_1,A_3,A_5\) are joined to one another by open paths inside \(D_N\), then \(\vartheta_N=\alpha^*\).
\end{lemma}

\begin{proof}
Let \(\gamma\) be one of the three interfaces, joining the marks \(x_a\) and \(x_b\). The loop representation turns at each medial vertex so as not to cross the open or dual-open edges through that vertex \cite[Section~4.1, p.~23]{bpw}. The loop touches each open edge it meets at the midpoint of the edge, so we read the statements below after the bounded local resolution of the medial loops at touching vertices, as in \cite[Section~3]{fourarm}. After this resolution, no open path and no dual-open path crosses \(\gamma\).

The points \(x_a,x_b\) cut \(\partial D_N\) into two open arcs, and each of the six arcs \(A_k\) lies in one of them. Suppose that both of these arcs contained a wired arc. An open path inside \(D_N\) joining those two wired arcs exists by hypothesis. Together with the wired boundary edges of the two arcs, it is a connected set of open edges joining the two sides of \(\gamma\), so it would cross \(\gamma\). This is excluded. Hence one of the two arcs cut out by \(x_a,x_b\) contains no wired arc. An arc between two marks that contains no wired arc is a single free arc, so \(x_a\) and \(x_b\) are the endpoints of one free arc. The three interfaces have six distinct endpoints, so they use the three free arcs once each, and \(\vartheta_N=\alpha^*\).
\end{proof}

The argument uses only connections inside \(D_N\). Wiring the arcs together outside \(D_N\) changes the law of the configuration, but not the interfaces of a given configuration.

\begin{remark}[The converse, and the external wiring]\label{rem:converse}
The converse also holds. Each interface of \(\alpha^*\) has on its primal side an open path inside \(\overline{D}_N\) from the wired arc at one of its ends to the wired arc at the other, so \(\{\vartheta_N=\alpha^*\}\) is the event that \(A_1,A_3,A_5\) are connected inside \(D_N\). More generally, the link pattern determines how the internal connections partition the three wired arcs. Wiring the arcs together outside \(D_N\) therefore multiplies the weight of a configuration by a factor that depends only on \(\vartheta_N\). Consequently the conditional law given \(\{\vartheta_N=\alpha\}\) does not depend on the external wiring, and \cite[Proposition~1.4]{bpw} applies under either reading of \cite[(1.2)]{bpw}. Boundary conditions in which the wired arcs are further wired together outside the domain, and the connection probabilities of the interfaces under them, are studied in \cite[Section~1.1, p.~6; Theorem~1.8, p.~12; Proposition~4.6, pp.~45--46]{fpw}.
\end{remark}

The input from the lattice is the following attachment lemma, proved in Section~\ref{sec:attachment}. In its statement, \(\Lambda_{2r}\) denotes the geometric square.

\begin{lemma}[Six-arc attachment with the pattern forced]\label{lem:E6}
Fix \(L\in(0,1/32)\). There are \(c_6>0\) and finite \(r_0,N_0\) such that for all \(N\ge N_0\), \(R=\lfloor LN\rfloor\) and \(r_0\le r\le R/32\),
\[
 \phi_{D_N}\bigl(\vartheta_N=\alpha^*\text{ and all three interfaces meet }\Lambda_{2r}\bigr)\ge c_6\,\pi_6(r,R).
\]
The constants depend on \(L\) and on the marks, and not on \(N\), \(r\), or the wiring of the wired arcs outside \(D_N\).
\end{lemma}

The proof separates the six arms using \cite[Theorem~8]{gmm}, connects the three primal arms by an open circuit near the centre, which forces \(\vartheta_N=\alpha^*\) by Lemma~\ref{lem:pattern}, and joins each arm to its own boundary arc. The inner separation leaves the whole inner flower domain unexplored, so joining three well-separated primal petals to a circuit there costs only a constant. Quasi-multiplicativity is not needed for this gluing. It is used only in the iteration below.

\subsection{The reduction}

Let \(\PP^x\) be the global \(3\)-\(\SLE_{16/3}\) in \((\D;x)\) associated with \(\alpha^*\) \cite[Definition~1.1, extended on p.~5]{bpw}: for each \(j\), the conditional law of the curve \(\eta_j\) given the other two is the chordal \(\SLE_{16/3}\) in the component of their complement that has the endpoints of \(\eta_j\) on its boundary. It exists and is unique \cite[Proposition~4.10]{bpw}.

\begin{proposition}[Reduction to one six-tuple]\label{prop:reduction}
Suppose that for some six-tuple \(x\) and for every \(\delta>0\) there is \(C_\delta<\infty\) such that
\begin{equation}\label{eq:G3x}
 \PP^x\bigl[\eta_j\cap\overline B(0,\varepsilon)\ne\emptyset,\ j=1,2,3\bigr]\le C_\delta\,\varepsilon^{10/3-\delta}
 \qquad\text{for all }\varepsilon\in(0,1).
\end{equation}
Then for every \(u>0\) there is \(T_u<\infty\) such that \(\pi_6(r,R)\le(r/R)^{10/3-u}\) for all integers \(R>r\ge r_6\) with \(R/r\ge T_u\).
\end{proposition}

The hypothesis concerns one domain, one interior point, one six-tuple of marks and the single pattern \(\alpha^*\). The constant may depend on the marks and on \(\delta\), and the exponent may be \(10/3-\delta\) for every \(\delta\). One six-tuple suffices because Lemma~\ref{lem:E6} holds for any marks. A uniform bound such as Corollary~\ref{cor:B1} gives \eqref{eq:G3x} for every \(x\).

\begin{proof}
Fix \(x\) for which \eqref{eq:G3x} holds and use these marks. Write \(\alpha_6=10/3\). Fix \(L\in(0,1/32)\), \(\delta>0\) and \(\varepsilon\in(0,1/32)\), and put \(R=\lfloor LN\rfloor\) and \(r=\lceil\varepsilon R\rceil\). For large \(N\) these radii satisfy the hypotheses of Lemma~\ref{lem:E6}.

\emph{Fixed ratio.} By Lemma~\ref{lem:E6},
\[
 \pi_6(\lceil\varepsilon R\rceil,R)\le c_6^{-1}\,\phi_{D_N}\bigl(\{\vartheta_N=\alpha^*\}\cap E_N\bigr),
\]
where \(E_N\) is the event that all three rescaled interfaces meet \(\overline B(0,2\sqrt2\lceil\varepsilon R\rceil/N)\). For large \(N\) this ball lies in \(\overline B(0,3\varepsilon L)\). By Lemma~\ref{lem:E6}, \(\phi_{D_N}(\vartheta_N=\alpha^*)>0\), so
\(\phi_{D_N}(\{\vartheta_N=\alpha^*\}\cap E_N)\le\phi_{D_N}(E_N\mid\vartheta_N=\alpha^*)\). No lower bound on \(\phi_{D_N}(\vartheta_N=\alpha^*)\) is needed here.

The set of triples of curves that all meet a fixed closed ball is closed for the metric of \cite[Section~1.2]{bpw}, which is \(\max_j\dist(\eta_j,\tilde\eta_j)\) with \(\dist\) the uniform distance modulo reparametrization: uniform limits of curves meeting a compact set meet it. The rescaled marked domains converge to \((\D;x)\) in the Carath\'eodory sense. Conditionally on \(\{\vartheta_N=\alpha^*\}\), the rescaled interfaces converge in law to the global \(3\)-\(\SLE_{16/3}\) associated with \(\alpha^*\) \cite[Proposition~1.4 with \(N=3\)]{bpw}, which is \(\PP^x\). By the portmanteau theorem and \eqref{eq:G3x},
\[
 \limsup_{N\to\infty}\phi_{D_N}(E_N\mid\vartheta_N=\alpha^*)
 \le\PP^x\bigl[\eta_j\cap\overline B(0,3\varepsilon L)\ne\emptyset,\ j=1,2,3\bigr]
 \le C_\delta(3\varepsilon L)^{\alpha_6-\delta}.
\]
Only the pattern \(\alpha^*\) enters, and there is no sum over patterns. Since \(0<L<1\), every sufficiently large integer equals \(\lfloor LN\rfloor\) for some \(N\). Hence
\begin{equation}\label{eq:ratio6}
 \limsup_{R\to\infty}\pi_6(\lceil\varepsilon R\rceil,R)\le C_*\,\varepsilon^{\alpha_6-\delta},
 \qquad C_*=c_6^{-1}C_\delta(3L)^{\alpha_6-\delta},
\end{equation}
and \(C_*\) does not depend on \(\varepsilon\).

\emph{Iteration over scales.} Write \(a=\alpha_6-\delta\) and take \(c_{\rm qm}\in(0,1]\) from \cite[Proposition~6.3]{dmt}, so that
\[
 c_{\rm qm}\,\pi_6(r,R)\le\pi_6(r,s)\,\pi_6(s,R)\qquad\text{for }r_6\le r<s<R .
\]
At \(q=2\) this is also \cite[Theorem~1.3]{cdch}. For fixed \(\varepsilon\), choose an integer \(R_0(\varepsilon)\) so large that \eqref{eq:ratio6} gives \(\pi_6(\lceil\varepsilon s\rceil,s)\le2C_*\varepsilon^a\) for all \(s\ge R_0(\varepsilon)\), and so that \(\lfloor\varepsilon s\rfloor\ge r_6\) in this range. The same bound holds with \(\lfloor\varepsilon s\rfloor\) as the inner radius, since \(\pi_6\) increases in the inner radius.

Let \(R>r\ge r_6\) and \(t=\max\{r,R_0(\varepsilon)\}\). Suppose first that \(R\ge t\). Put \(s_0=R\) and \(s_{i+1}=\lfloor\varepsilon s_i\rfloor\) up to the first term below \(t\), say \(s_{m+1}<t\). Then \(s_m\ge r\), so \(\pi_6(r,R)\le\pi_6(s_m,R)\) if \(m\ge1\). Each \(s_i\) with \(i\le m\) is at least \(R_0(\varepsilon)\), so repeated quasi-multiplicativity gives
\[
 \pi_6(s_m,R)\le c_{\rm qm}^{-(m-1)}\prod_{i=0}^{m-1}\pi_6(s_{i+1},s_i)\le\bigl(K\varepsilon^a\bigr)^m,
 \qquad K=\max\{1,2C_*/c_{\rm qm}\}.
\]
The same bound for \(\pi_6(r,R)\) holds trivially if \(m=0\). Each floor loses at most \(1\), so \(s_{m+1}\ge\varepsilon^{m+1}R-(1-\varepsilon)^{-1}\), and hence \(\varepsilon^{m+1}R<t+(1-\varepsilon)^{-1}\). Choose \(\varepsilon\) so small that \(\beta=a-\log K/\log(1/\varepsilon)>0\). Then
\[
 (K\varepsilon^a)^m=(\varepsilon^m)^\beta
 \le\Bigl(\frac{t+(1-\varepsilon)^{-1}}{\varepsilon R}\Bigr)^\beta
 \le C_\varepsilon\,(r/R)^\beta,
\]
uniformly in \(r\ge r_6\), where in the last step we used \(t\le(1+R_0(\varepsilon)/r_6)\,r\). With an enlarged constant this estimate also covers \(R<t\), when \(R/r\) is bounded in terms of \(\varepsilon\). Given \(u>0\), take \(\delta=u/4\) and then \(\varepsilon\) so small that \(\beta>\alpha_6-u/2\). Then \(\pi_6(r,R)\le C_\varepsilon(r/R)^{\alpha_6-u/2}\le(r/R)^{\alpha_6-u}\) as soon as \((R/r)^{u/2}\ge C_\varepsilon\), which defines \(T_u\). The fixed-ratio scaling limit and the limit of large annulus ratios are never exchanged.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:A}}

\emph{Upper bound.} At \(\kappa=16/3\), the measure \(\PP^x\) of Proposition~\ref{prop:reduction} is the measure \(\PP_z\) of Section~\ref{sec:intro-B} with \(z=(x_2,x_3,x_4,x_5,x_6,x_1)\). Indeed, the extension of \cite[Definition~1.1]{bpw} on pp.~4--5 and \cite[Definition~3.1]{flpw} are the same resampling property on the same space of curves: the definition of \(X^\alpha_0\) in \cite[pp.~4--5]{bpw} and in \cite[(3.3)]{flpw} is word for word the same. Uniqueness holds by \cite[Proposition~4.10]{bpw} or \cite[Theorem~3.2(1)]{flpw}. Corollary~\ref{cor:B1} at \(\kappa=16/3\), where \(\alpha_6=10/3\), therefore gives \eqref{eq:G3x} for every \(x\), and Proposition~\ref{prop:reduction} gives the upper bound.

\emph{Lower bound.} Apply \cite[Theorem~1.4]{thermal} at \(j=3\). Its exponent \((16\cdot9-(\kappa-4)^2)/(8\kappa)\) equals \(10/3\) at \(\kappa=16/3\). Its chordal input is the convergence in law of the rescaled chordal FK interface, in disc approximations with two Dobrushin marks, to chordal \(\SLE_\kappa\) in the uniform metric modulo reparametrization. At \(q=2\) this is supplied by Chelkak, Duminil-Copin, Hongler, Kemppainen and Smirnov \cite[Theorem~2]{cdhks}. As specified in \cite[Section~6]{thermal}, the proof uses only the lower half of Wu's interior estimate \cite[Proposition~3, equation~(20)]{wu}. Its threshold is a microscopic threshold for six arms as in \cite[Section~6]{dmt}, and we take \(r_6\) at least as large.

Enlarging \(T_u\) to cover both bounds proves Theorem~\ref{thm:A}. \qed

\begin{remark}[Other cluster weights]\label{rem:otherq}
Lemma~\ref{lem:pattern} is deterministic, and Lemma~\ref{lem:E6} holds for \(1\le q<4\) with the same proof: \cite[Theorem~8]{gmm} covers \(q\in[1,4]\), and \cite[Theorem~1.2, (1.2) and (2.4)]{dmt} cover \(1\le q<4\). For \(1<q<4\), let \(\kappa(q)=4\pi/\arccos(-\sqrt q/2)\in(4,6)\). An upper bound with exponent \(\alpha_6(\kappa(q))\) would need, in addition to Theorem~\ref{thm:B} at \(\kappa(q)\), the convergence of the three interfaces conditionally on the pattern \(\alpha^*\) to the global \(3\)-\(\SLE_{\kappa(q)}\) (compare \cite[Remark~4.12]{bpw}). At \(q=4\), \cite[Theorem~1.2]{dmt} is not available, and the channel estimates of Section~\ref{sec:attachment} would need the crossing estimates in tubes of \cite[Proposition~6]{gmm}.
\end{remark}

\section{Proof of Theorem~\ref{thm:B}}\label{sec:thmB}

Throughout Sections~\ref{sec:thmB}--\ref{sec:confinement}, \(\kappa\in(4,8)\) is fixed, and constants may depend on \(\kappa\). We use the notation of Section~\ref{sec:intro-B}. This section states four ingredients and derives Theorem~\ref{thm:B} and its corollaries from them. The ingredients are proved in Sections~\ref{sec:martingale}--\ref{sec:confinement}.

\subsection{Radial coordinates and relabelling}\label{sec:radial}

We write radial Loewner chains in the covering coordinate: \(\tilde g_t\) solves
\(\partial_t\tilde g_t(x)=\cot_2(\tilde g_t(x)-W_t)\), \(\tilde g_0(x)=x\), so that \(e^{i\tilde g_t(x)}=g_t(e^{ix})\), where \(g_t:\D\setminus K_t\to\D\) is conformal with \(g_t(0)=0\) and \(g_t'(0)=e^t\). For marks \(e^{iv_j}\) put \(V_j(t)=\tilde g_t(v_j)\). Then
\begin{equation}\label{eq:radial}
 dV_j=\cot_2(V_j-W)\,dt,\qquad \partial_t\log\tilde g_t'(v_j)=-\tfrac12\csc_2^2(V_j-W).
\end{equation}
The \emph{lifetime} \(T\) of a radial chain with marks is the first time at which some mark lies in the hull \(K_t\), equivalently some \(V_j-W\) reaches \(0\) modulo \(2\pi\).

Let \(z\in\X\) and \(k\in\{1,2,3\}\). We parametrize \(\eta_k\) by its radial capacity seen from \(0\). Its lifetime \(T_k\) is the first time at which one of the five other marks lies in its radial hull. For \(t<T_k\) let \(Z_t\in\X\) be the configuration formed by the images of the tip and of the five other marks, \(Z_t=(e^{iW_t},e^{iV_j(t)})\), with the tip in the place of \(a_k\).

\begin{lemma}[Relabelling]\label{lem:relabel}
The functions \(Z^\circ_\alpha\) and \(G\) are invariant under the relabelling \((a_k,b_k)\mapsto(a_{k+1},b_{k+1})\), and the relabelled polygon carries the same measure \(\PP_z\).
\end{lemma}

\begin{proof}
M\"obius covariance (COV) covers only M\"obius maps that preserve the order \(x_1<\dots<x_6\), so the invariance of \(Z^\circ_\alpha\) under the cyclic shift by two labels is an additional property. It holds by \cite[Lemma~4.9, p.~56]{flpw}, which applies for \(\kappa\in(4,8)\) and any M\"obius map, rotations of the labels included, to the functions of \cite[Definition~4.1]{flpw}. These functions are the pure partition functions \cite[Section~4, opening paragraph, p.~52, and the uniqueness in Definition~1.9]{flpw}. The lemma gives
\[
 Z_\alpha(x)=\prod_{i=1}^6|\varphi'(x_i)|^h\,Z_{\varphi(\alpha)}\bigl(\varphi(x_3),\dots,\varphi(x_6),\varphi(x_1),\varphi(x_2)\bigr)
\]
for every M\"obius map \(\varphi\) with \(\varphi(x_3)<\dots<\varphi(x_6)<\varphi(x_1)<\varphi(x_2)\). For the neighbour pattern \(\alpha=\{\{1,2\},\{3,4\},\{5,6\}\}\) the induced relabelling gives \(\varphi(\alpha)=\alpha\). Hence \(Z^\circ_\alpha\) is invariant under the shift. Since \(Z_6\) is symmetric, so is \(G\). Independently, \(Z_\alpha\) is the function of Zhan's formula by Lemma~\ref{lem:Z}, Zhan's function \(F\) is symmetric \cite[Theorem~3.9(i), p.~30, continued analytically in Theorem~5.8]{zhan26}, and the shift permutes the three link cross-ratios cyclically. Finally, the resampling property does not depend on the labels, so the relabelled polygon carries a global \(3\)-\(\SLE_\kappa\), which is \(\PP_z\) by uniqueness \cite[Theorem~3.2(1)]{flpw}.
\end{proof}

\subsection{The four ingredients}

\begin{lemma}[Local martingale]\label{lem:M}
Let \(z\in\X\) and \(k\in\{1,2,3\}\). Under \(\PP_z\),
\[
 M_t=e^{\alpha_6t}\,G(Z_t),\qquad0\le t<T_k,
\]
is a positive continuous local martingale. Consequently, for every stopping time \(\tau\) of \(\eta_k\),
\begin{equation}\label{eq:supermart}
 \E_z\bigl[\mathbf 1_{\{\tau<T_k\}}\,e^{\alpha_6\tau}\,G(Z_\tau)\bigr]\le G(z).
\end{equation}
\end{lemma}

The proof is in Section~\ref{sec:martingale}. Next we stop the three curves, one after another, at a circle. Fix \(z\in\X\) and \(0<\rho<1\). All statements are under \(\PP_z\) and hold almost surely. By Lemma~\ref{lem:marks}, almost surely no curve passes through a mark of another curve.

\emph{Stage~1.} Let \(\tau_1\) be the first time \(\eta_1\) hits \(\overline B(0,\rho)\), and \(D_1=\{\tau_1<T_1\}\). On \(D_1\), let \(U^{(1)}\) be the component of \(0\) in \(\D\setminus\eta_1[0,\tau_1]\) and \(g^{(1)}:U^{(1)}\to\D\) the conformal map with \(g^{(1)}(0)=0\) and \((g^{(1)})'(0)=e^{t_1}>0\). The six prime ends \(\eta_1(\tau_1),b_1,a_2,b_2,a_3,b_3\) of \(U^{(1)}\) are distinct and in counterclockwise order, and \(z^{(1)}\in\X\) is their image. The tip \(y=\eta_1(\tau_1)\) lies on \(\partial B(0,\rho)\) and not on \(\eta_1[0,\tau_1)\), and it is a single prime end. Indeed, two accesses to \(y\) would form a loop in \(U^{(1)}\cup\{y\}\). The connected set \(\eta_1[0,\tau_1)\cup\partial\D\) is disjoint from that loop and lies on one side of it. The other side then contains no boundary point, and the two accesses are equivalent.

\emph{Stage~2.} On \(D_1\), repeat in \(U^{(1)}\) with \(\eta_2\). Let \(\tau_2\) be the first time \(\eta_2\) hits \(\overline B(0,\rho)\), and \(T_2\) the first time one of the marks \(\eta_1(\tau_1),b_1,b_2,a_3,b_3\) is not on the boundary of the component of \(0\) in \(U^{(1)}\setminus\eta_2[0,t]\). Put \(D_2=D_1\cap\{\tau_2<T_2\}\), let \(U^{(2)}\) be the component of \(0\) in \(U^{(1)}\setminus\eta_2[0,\tau_2]\) and \(g^{(2)}:U^{(2)}\to\D\) the conformal map with \(g^{(2)}(0)=0\) and \((g^{(2)})'(0)=e^{t_1+t_2}\), and let \(z^{(2)}\in\X\) be the image of \((\eta_1(\tau_1),b_1,\eta_2(\tau_2),b_2,a_3,b_3)\).

\emph{Stage~3.} The same with \(\eta_3\) in \(U^{(2)}\) gives \(D=D_3=D_2\cap\{\tau_3<T_3\}\), \(U^{(3)}\), and \(g^{(3)}\) with \((g^{(3)})'(0)=e^{t_\Sigma}\), \(t_\Sigma=t_1+t_2+t_3\), and
\[
 z^{(3)}:=g^{(3)}\bigl(\eta_1(\tau_1),b_1,\eta_2(\tau_2),b_2,\eta_3(\tau_3),b_3\bigr)\in\X .
\]
The three pieces \(\eta_k[0,\tau_k]\) do not enter \(B(0,\rho)\), so \(B(0,\rho)\subset U^{(3)}\) and \(\eta_3(\tau_3)\in\partial U^{(3)}\cap\partial B(0,\rho)\). By the Koebe quarter theorem, the conformal radius \(e^{-t_\Sigma}\) of \(U^{(3)}\) at \(0\) is at most \(4\rho\):
\begin{equation}\label{eq:koebe}
 e^{t_\Sigma}\ge\frac1{4\rho}\qquad\text{on }D.
\end{equation}

\begin{proposition}[Stopping at a circle]\label{prop:S}
For \(z\in\X\) and \(0<r<\rho<1\):
\begin{enumerate}
\item \(\E_z\bigl[\mathbf 1_D\,G(z^{(3)})\bigr]\le(4\rho)^{\alpha_6}\,G(z)\);
\item if \(\psi\) is a continuous function on \(\X\) with \(f(w,r/\rho)\le\psi(w)\) for all \(w\in\X\), then \(f(z,r)\le\E_z\bigl[\mathbf 1_D\,\psi(z^{(3)})\bigr]\);
\item \(\PP_z[D]\le f(z,\rho)\).
\end{enumerate}
\end{proposition}

Item~2 is stated with a continuous majorant so that the measurability of \(w\mapsto f(w,\cdot)\) is never needed. The proof is in Section~\ref{sec:stopping}.

\begin{lemma}[Bounds on \(G\)]\label{lem:G}
There are \(0<c_G\le C_G<\infty\) such that \(c_G\,\Pi(z)\le G(z)\le C_G\,\Pi(z)\) for all \(z\in\X\), with \(\Pi\) as in \eqref{eq:Pi}. In particular \(\sup_\X G<\infty\), and there is \(c'_G>0\) with
\begin{equation}\label{eq:Glower}
 G(z)\ge c'_G\,m(z)^{p},\qquad p=\frac{48-3\kappa}\kappa .
\end{equation}
\end{lemma}

The proof is in Section~\ref{sec:partition}. Note that \(p\in(3,9)\).

\begin{lemma}[A priori estimate]\label{lem:AP}
There is \(C_0<\infty\) such that \(f(z,r)\le C_0\,m(z)^{\theta_0}\) for all \(z\in\X\) and \(0<r\le1/8\), with \(\theta_0=(1-\kappa/8)/(12\pi^2)\).
\end{lemma}

The proof is in Section~\ref{sec:confinement}.

\subsection{The iteration}\label{sec:iteration}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
The bound \(\sup G<\infty\) is part of Lemma~\ref{lem:G}. Put \(\theta'=\theta_0/p\in(0,1)\). Define
\[
 \gamma_n=1-(1-\theta')^{2^n},\qquad
 \beta_n=\alpha_6\bigl(1-(1-\theta')^{2^n-1}\bigr),\qquad
 s_n=8^{-2^n},
\]
so that \(\gamma_0=\theta'\), \(\beta_0=0\), \(s_0=1/8\), and
\[
 \gamma_{n+1}=\gamma_n(2-\gamma_n),\qquad
 \beta_{n+1}=\alpha_6\gamma_n+\beta_n(1-\gamma_n),\qquad
 s_{n+1}=s_n^2 .
\]
We prove by induction the following claim.

\emph{Claim \(H_n\).} There is \(B_n<\infty\) such that \(f(z,r)\le B_n\,G(z)^{\gamma_n}\,r^{\beta_n}\) for all \(z\in\X\) and \(0<r\le s_n\).

\emph{\(H_0\).} By Lemma~\ref{lem:AP} and \eqref{eq:Glower}, for \(r\le1/8\),
\(f(z,r)\le C_0\,m(z)^{\theta_0}\le C_0\,(G(z)/c'_G)^{\theta_0/p}\).

\emph{\(H_n\Rightarrow H_{n+1}\).} Let \(r\le s_n^2\) and \(\rho=r/s_n\), so that \(r<\rho\le s_n<1\) and \(r/\rho=s_n\). The function \(\psi=B_ns_n^{\beta_n}G^{\gamma_n}\) is continuous on \(\X\), and \(H_n\) at the radius \(s_n\) gives \(f(w,s_n)\le\psi(w)\) for all \(w\). By Proposition~\ref{prop:S}(2), H\"older's inequality with exponents \(1/\gamma_n\) and \(1/(1-\gamma_n)\), Proposition~\ref{prop:S}(1) and (3), and \(H_n\) at \((z,\rho)\),
\[
\begin{aligned}
 f(z,r)&\le\E_z\bigl[\mathbf 1_D\,\psi(z^{(3)})\bigr]
 =B_ns_n^{\beta_n}\,\E_z\bigl[\mathbf 1_D\,G(z^{(3)})^{\gamma_n}\bigr]
 \le B_ns_n^{\beta_n}\bigl(\E_z[\mathbf 1_D\,G(z^{(3)})]\bigr)^{\gamma_n}\,\PP_z[D]^{1-\gamma_n}\\
 &\le B_ns_n^{\beta_n}\bigl((4\rho)^{\alpha_6}G(z)\bigr)^{\gamma_n}\bigl(B_nG(z)^{\gamma_n}\rho^{\beta_n}\bigr)^{1-\gamma_n}
 =B_n^{2-\gamma_n}\,4^{\alpha_6\gamma_n}\,s_n^{\beta_n-\beta_{n+1}}\;G(z)^{\gamma_{n+1}}\,r^{\beta_{n+1}} .
\end{aligned}
\]
This is \(H_{n+1}\).

Given \(\delta>0\), choose \(n\) with \((1-\theta')^{2^n}\le\delta\) and \(\alpha_6(1-\theta')^{2^n-1}\le\delta\). Then \(\gamma_n\ge1-\delta\) and \(\beta_n\ge\alpha_6-\delta\), and \(H_n\) gives, for \(r\le r_\delta:=s_n\),
\[
 f(z,r)\le B_n\,(\sup G)^{\gamma_n-1+\delta}\,G(z)^{1-\delta}\,r^{\alpha_6-\delta}.
\]
The constants depend only on \(\kappa\) and \(\delta\).
\end{proof}

The constants are explicit but poor. At \(\kappa=16/3\) we have \(\theta_0=1/(36\pi^2)\) and \(p=6\), so \(\theta'\approx4.7\cdot10^{-4}\), and \(n\) is of order \(\log_2(\log(1/\delta)/\theta')\).

\subsection{Proofs of the corollaries}

\begin{proof}[Proof of Corollary~\ref{cor:B1}]
For \(\varepsilon\le r_\delta\) this is Theorem~\ref{thm:B} with \(\sup G<\infty\). For \(\varepsilon>r_\delta\) the probability is at most \(1\le r_\delta^{-\alpha_6}\varepsilon^{\alpha_6}\le r_\delta^{-\alpha_6}\varepsilon^{\alpha_6-\delta}\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:B2}]
The global \(3\)-\(\SLE_\kappa\) in \(D\) is defined as a pushforward by conformal invariance \cite[Definition~3.4, p.~40]{flpw}. Let \(g:D\to\D\) be conformal with \(g(z_0)=0\). The image of the global \(3\)-\(\SLE_\kappa\) in \(D\) under \(g\) is \(\PP_{g(a_1),\dots,g(b_3)}\). By the Schwarz lemma applied to \(g\) on \(B(z_0,\dist(z_0,\partial D))\), we have \(g(\overline B(z_0,r))\subset\overline B(0,r/\dist(z_0,\partial D))\). Apply Corollary~\ref{cor:B1} with \(\varepsilon=r/\dist(z_0,\partial D)\).
\end{proof}

Corollary~\ref{cor:B2} is the analogue of Zhan's bound \cite[Theorem~1.1, (1.3)]{zhan} for three curves, up to the loss \(\delta\) in the exponent.

\subsection{Remarks: two curves and more curves}\label{sec:more-curves}

\emph{Two curves.} The same proof with two curves, the product \(Z_4\) over the four marks, and the explicit two-link formula \cite[(2.4)]{zhan26} gives \(\PP[\text{both curves meet }\overline B(0,r)]\le C_\delta\,r^{\alpha_4-\delta}\) with \(\alpha_4=(12-\kappa)(\kappa+4)/(8\kappa)\). Zhan's theorem \cite[Theorem~1.1]{zhan} is sharper: it has no loss \(\delta\) and gives the asymptotics. The agreement of the exponents is a check of the method.

\begin{remark}[Consecutive pairings of \(N\) curves]\label{rem:N}
Let \(N\ge2\), let \(a_1,b_1,\dots,a_N,b_N\) be distinct points of \(\partial\D\) in counterclockwise order, and let \(\alpha_N=\{\{a_k,b_k\}:k\le N\}\). Let \(m(z)\) be the length of the shortest free arc \((a_k,b_k)\), let \(Z_{2N}\) be the product of \(|\sin_2|^{2/\kappa}\) over all pairs of the \(2N\) points, and let \(G_N=Z_{2N}/Z^\circ_{\alpha_N}\). Suppose that for some \(q_N<\infty\) and \(C<\infty\)
\[
 Z^\circ_{\alpha_N}(z)\le C\,m(z)^{-q_N}\prod_{k=1}^N|b_k-a_{k+1}|^{2/\kappa}
 \quad\text{for all configurations},\tag{UB\(_N\)}
\]
with \(a_{N+1}=a_1\). In words, the pure partition function vanishes at the rate \(2/\kappa\) in the length of every wired arc, uniformly when several wired arcs are short. Then \(G_N\ge c\,m(z)^{p_N}\) for some \(c>0\) and \(p_N<\infty\), and for every \(\delta>0\) the probability that all \(N\) curves meet \(\overline B(0,r)\) is at most \(C_\delta(z)\,r^{\alpha_{2N}-\delta}\). The bound (UB\(_2\)) follows from the explicit two-link formula \cite[(2.4)]{zhan26}, and (UB\(_3\)) from Lemma~\ref{lem:Z}. We do not know whether (UB\(_N\)) holds for \(N\ge4\). The bounds \cite[(5.3) and Corollary~5.7]{flpw} do not give it. Without a lower bound on \(Z^\circ_{\alpha_N}\), \(\sup G_N\) may be infinite, so the constant \(C_\delta(z)\) may depend on the marks.
\end{remark}

\emph{\(N\) curves (Remark~\ref{rem:N}).} Sections~\ref{sec:martingale}, \ref{sec:stopping} and~\ref{sec:confinement}, and the iteration above, use nothing specific to \(N=3\). The inputs \cite[Theorem~3.2 and Lemma~4.9]{flpw} and \cite[Theorem~4.2 and Proposition~2.1]{zhan23} hold for every \(N\). Lemma~\ref{lem:product} below gives \(\lambda_{2N}=(2N-1)(2N+1)/(2\kappa)\) and \(\lambda_{2N}-\lambda_\alpha=\alpha_{2N}\), and Proposition~\ref{prop:C} concerns a single curve. The only place where \(N=3\) enters is the lower bound \eqref{eq:Glower}. Every chord in \(Z_{2N}\) other than the wired-arc chords \(|b_k-a_{k+1}|\) joins two marks that have a whole free arc on each side, as in the proof of Lemma~\ref{lem:G}, so it is at least \(\frac2\pi m(z)\). Under (UB\(_N\)) the wired-arc chords cancel in \(G_N\), and \(G_N\ge c\,m(z)^{p_N}\) with \(p_N<\infty\). The iteration then runs as above, except that the final step uses \(G_N(z)^{\gamma_n}\) itself instead of \(\sup G_N\), which may be infinite. This gives the bound \(C_\delta(z)\,r^{\alpha_{2N}-\delta}\) of Remark~\ref{rem:N}.

\section{The local law and the martingale}\label{sec:martingale}

We use the radial coordinates of Section~\ref{sec:radial}. For a smooth function \(\psi(w,v_1,\dots,v_n)\) and \(\lambda\in\R\) let
\[
 \cR_\lambda\psi=\frac\kappa2\partial_w^2\psi+\sum_j\cot_2(v_j-w)\,\partial_{v_j}\psi-\frac h2\sum_j\csc_2^2(v_j-w)\,\psi+\lambda\psi .
\]
By It\^o's formula and \eqref{eq:radial}, under radial \(\SLE_\kappa\) (\(W=\sqrt\kappa B\)) the process \(e^{\lambda t}\prod_j\tilde g_t'(v_j)^h\,\psi(W_t,V_t)\) is a local martingale on \([0,T)\) if and only if \(\cR_\lambda\psi=0\) along the path. If \(\psi>0\) and this holds, then by Girsanov's theorem, weighting by this process gives the radial chain with
\(dW=\sqrt\kappa\,dB+\kappa\,\partial_w\log\psi(W,V)\,dt\).

\subsection{Two explicit solutions}

\begin{lemma}[The product]\label{lem:product}
For \(n\ge1\) let \(\psi_n(w,v_1,\dots,v_n)=\prod|\sin_2(\cdot-\cdot)|^{2/\kappa}\), the product over all pairs of the \(n+1\) points. Then \(\cR_\lambda\psi_n=0\) with \(\lambda=\lambda_{n+1}:=n(n+2)/(2\kappa)\).
\end{lemma}

\begin{proof}
Put \(a=2/\kappa\), \(x_j=(w-v_j)/2\) and \(c_j=\cot x_j\). Then \(\cot_2(v_j-w)=-c_j\), \(\csc_2^2(v_j-w)=1+c_j^2\), and \(\cot_2(v_j-v_k)=\cot(x_k-x_j)=(c_jc_k+1)/(c_j-c_k)\).
\begin{itemize}
\item \(\partial_w\log\psi_n=\frac a2\sum_jc_j\) and \(\partial_w^2\log\psi_n=-\frac a4\sum_j(1+c_j^2)\), so \(\partial_w^2\psi_n/\psi_n=\frac{a^2}4\bigl(\sum_jc_j\bigr)^2-\frac a4\sum_j(1+c_j^2)\).
\item \(\partial_{v_j}\log\psi_n=\frac a2\bigl[-c_j+\sum_{k\ne j}\frac{c_jc_k+1}{c_j-c_k}\bigr]\), so \(\sum_j(-c_j)\,\partial_{v_j}\log\psi_n=\frac a2\bigl[\sum_jc_j^2-\sum_{j<k}(c_jc_k+1)\bigr]\), because \(c_j\frac{c_jc_k+1}{c_j-c_k}+c_k\frac{c_jc_k+1}{c_k-c_j}=c_jc_k+1\).
\item Hence
\[
 \frac{\cR_\lambda\psi_n}{\psi_n}=\frac\kappa2\Bigl[\frac{a^2}4\Bigl(\sum_jc_j\Bigr)^2-\frac a4\sum_j(1+c_j^2)\Bigr]
 +\frac a2\Bigl[\sum_jc_j^2-\sum_{j<k}(c_jc_k+1)\Bigr]-\frac h2\sum_j(1+c_j^2)+\lambda .
\]
\end{itemize}
The coefficient of \(\sum_jc_j^2\) is \(\frac1{2\kappa}-\frac14+\frac1\kappa-\frac h2=0\), since \(\frac h2=\frac3{2\kappa}-\frac14\). The coefficient of \(\sum_{j<k}c_jc_k\) is \(\frac1\kappa-\frac1\kappa=0\). The constant term is \(-\frac n4-\frac{n(n-1)}{2\kappa}-n\bigl(\frac3{2\kappa}-\frac14\bigr)+\lambda=\lambda-\frac{n(n+2)}{2\kappa}\).
\end{proof}

Thus \(\lambda_2=12/(8\kappa)\), \(\lambda_4=60/(8\kappa)\), which is the exponent in Zhan's martingale \cite[(3.23)]{zhan}, and \(\lambda_6=140/(8\kappa)\). The drift produced by \(\psi_n\) is \(\kappa\,\partial_w\log\psi_n=\sum_j\cot_2(W-V_j)\), so the weighted chain is radial \(\SLE_\kappa(2,\dots,2)\).

\begin{lemma}[One chord]\label{lem:chord}
The function \(\psi(w,v)=|\sin_2(w-v)|^{-2h}\) satisfies \(\cR_\lambda\psi=0\) with
\(\lambda=\lambda_\alpha:=(\kappa-6)(\kappa-2)/(8\kappa)\), and \(\kappa\,\partial_w\log\psi=\frac{\kappa-6}2\cot_2(w-v)\).
\end{lemma}

\begin{proof}
With \(a=-2h\) and \(c=\cot_2(w-v)\),
\(\cR_\lambda\psi/\psi=\frac\kappa2\bigl[\frac{a^2}4c^2-\frac a4(1+c^2)\bigr]+\frac a2c^2-\frac h2(1+c^2)+\lambda\).
The coefficient of \(c^2\) is \(h\bigl(\frac{\kappa h}2+\frac\kappa4-\frac32\bigr)=0\). The constant term is \(\frac{\kappa h}4-\frac h2+\lambda\), which vanishes for \(\lambda=\frac{h(2-\kappa)}4=\lambda_\alpha\).
\end{proof}

So the radial \(\SLE_\kappa\) weighted by \(N_t=e^{\lambda_\alpha t}\tilde g_t'(v)^h|\sin_2(W_t-V_t)|^{-2h}\) is the radial \(\SLE_\kappa(\kappa-6)\) with force point \(e^{iv}\). By the coordinate change of Schramm and Wilson \cite[Theorem~3, p.~4]{sw}, this is the chordal \(\SLE_\kappa\) in \(\D\) from \(e^{iw}\) to \(e^{iv}\), up to the time at which \(0\) or \(e^{iv}\) is swallowed. Here \cite[Theorem~3]{sw} is applied with \(X=\D\), \(Y=\HH\), a single force point of weight \(\kappa-6\), and a M\"obius map sending \(e^{iv}\) to \(\infty\). By the remark preceding that theorem \cite[p.~4]{sw}, a force point at \(\infty\) has no effect on a chordal \(\SLE\), and the stopping time may be taken as the first time at which the preimage \(e^{iv}\) of \(\infty\) is swallowed.

\subsection{Chordal partition functions on the circle}

Let \(Z\) be a positive smooth function on \(\fX_{2N}=\{x_1<\dots<x_{2N}\}\) that satisfies the null-vector equation for \(i=1\) and M\"obius covariance:
\[
 \Bigl[\frac\kappa2\partial_1^2+\sum_{j\ge2}\Bigl(\frac2{x_j-x_1}\partial_j-\frac{2h}{(x_j-x_1)^2}\Bigr)\Bigr]Z=0,\qquad
 Z(x)=\prod_{i}\varphi'(x_i)^h\,Z(\varphi(x_1),\dots,\varphi(x_{2N}))
\]
for M\"obius maps \(\varphi\) of \(\HH\) with \(\varphi(x_1)<\dots<\varphi(x_{2N})\) \cite[(2.1) and (2.2), p.~5]{zhan26}. Let \(Z^\circ\) be its circle version, defined as in \eqref{eq:G}. Since a M\"obius map satisfies \(|\varphi(u)-\varphi(v)|=|\varphi'(u)|^{1/2}|\varphi'(v)|^{1/2}|u-v|\), the function \(Z^\circ\) is obtained from any formula for \(Z\) in terms of differences and cross-ratios by replacing \(|x_i-x_j|\) with the chord \(|e^{i\theta_i}-e^{i\theta_j}|=2|\sin_2(\theta_i-\theta_j)|\).

The Loewner chain associated with \(Z\) from \(x_1\) in \(\HH\) is the chordal Loewner chain with driving function \(dW_t=\sqrt\kappa\,dB_t+\kappa(\partial_1\log Z)(W_t,V^2_t,\dots,V^{2N}_t)\,dt\), \(dV^j_t=2\,dt/(V^j_t-W_t)\) \cite[Definition~3.1 and (3.4)]{flpw}. It is defined until the curve hits \([x_2,+\infty)\).

\begin{lemma}[Radial form]\label{lem:circle}
Let \(Z\) be as above. Then \(\cR_{\lambda_\alpha}Z^\circ=0\), with \(w=\theta_1\) as the first variable. Let \(\eta\) be the Loewner chain associated with \(Z\) from \(x_1\) in \(\HH\), and let \(\varphi:\HH\to\D\) be a M\"obius map and \(p=\varphi(\infty)\). Then \(\varphi(\eta)\), parametrized by radial capacity seen from \(0\), is, up to the time \(T^{(p)}\) defined below, the radial Loewner chain with
\begin{equation}\label{eq:radial-law}
 dW=\sqrt\kappa\,dB+\kappa\,\partial_w\log Z^\circ(W,V)\,dt,\qquad dV_j=\cot_2(V_j-W)\,dt .
\end{equation}
Here \(T^{(p)}\) is the first time at which \(0\) and \(p\) are disconnected by \(\varphi(\eta)\), or a mark is disconnected from \(0\) or from \(p\).
\end{lemma}

A hit of the arc from \(\varphi(x_2)\) to \(p\), the image of \([x_2,+\infty)\), disconnects a mark or \(p\) from \(0\). So \(T^{(p)}\) is at most the lifetime of the chordal chain. For marks in the order used in Lemma~\ref{lem:L} below, \(T^{(p)}\) is nondecreasing as \(p\) moves along the arc from \(a_1\) towards \(b_3\).

\begin{proof}
Let \(g_t\) be the chordal maps of a chordal \(\SLE_\kappa\) in \(\HH\) from \(x_1\) to \(\infty\), with driving function \(W^{\rm ch}\). By It\^o's formula and the null-vector equation,
\[
 \tilde M_t=\prod_{j\ge2}g_t'(x_j)^h\,Z\bigl(W^{\rm ch}_t,g_t(x_2),\dots,g_t(x_{2N})\bigr)
\]
is a local martingale up to the first time a mark is swallowed. By Girsanov's theorem, the \(\SLE_\kappa\) weighted by \(\tilde M\) has the driving function of \cite[(3.4)]{flpw}, so \(\eta\) is this weighted \(\SLE\).

Let \(z_0=\varphi^{-1}(0)\), let \(\tilde g_t\) be the radial maps of \(\varphi(\eta)\) after the time change, and let \(A_t=g^{\rm rad}_t\circ\varphi\circ g_t^{-1}\). This is a M\"obius map \(\HH\to\D\) with \(A_t(\infty)=e^{iV_p(t)}\) and \(A_t^{-1}(0)=g_t(z_0)=:\zeta_t\).
\begin{itemize}
\item By (COV) for \(A_t\) and the chain rule, \(\tilde M_t=c\,|A_t'(W^{\rm ch}_t)|^h\prod_{j\ge2}\tilde g_t'(v_j)^h\,Z^\circ(W_t,V_t)\), where \(c=\prod_{j\ge2}|(\varphi^{-1})'(\varphi(x_j))|^{-h}\) is a constant.
\item A M\"obius map \(A:\HH\to\D\) with \(A(\infty)=q\) and \(A^{-1}(0)=\zeta\) is \(A(x)=q(x-\zeta)/(x-\bar\zeta)\). It satisfies \(|A(x)-q|=2\Im\zeta/|x-\zeta|\) and \(|A'(x)|=2\Im\zeta/|x-\zeta|^2=|A(x)-q|^2/(2\Im\zeta)\) for real \(x\). So \(|A_t'(W^{\rm ch}_t)|^h=(2|\sin_2(W_t-V_p(t))|)^{2h}/(2\Im\zeta_t)^h\).
\item Comparing \(g^{\rm rad}_t\circ\varphi=A_t\circ g_t\) near \(\infty\), where \(g_t(y)=y+o(1)\), gives \(|\tilde g_t'(p)|=\Im\zeta_t/\Im z_0\).
\item By Lemma~\ref{lem:chord} and \cite[Theorem~3]{sw}, the chordal \(\SLE_\kappa\) from \(\varphi(x_1)\) to \(p\) in \(\D\) is the radial \(\SLE_\kappa\) weighted by \(N_t=e^{\lambda_\alpha t}\tilde g_t'(p)^h|\sin_2(W_t-V_p(t))|^{-2h}\).
\end{itemize}
Multiplying, \(N_t\tilde M_t=c'\,e^{\lambda_\alpha t}\prod_{j\ge2}\tilde g_t'(v_j)^h\,Z^\circ(W_t,V_t)\): the point \(p\) drops out. So \(\varphi(\eta)\) is the radial \(\SLE_\kappa\) weighted by this process, up to the first time that \(0\), \(p\) or a mark is swallowed. A density process is a local martingale, so \(\cR_{\lambda_\alpha}Z^\circ=0\) along the path. Every configuration on the circle is \(\varphi(x)\) for some \(\varphi\) and \(x\), and the drift is continuous, so the equation holds everywhere. Girsanov's theorem gives \eqref{eq:radial-law} up to \(T^{(p)}\).
\end{proof}

For \(N=1\), Lemma~\ref{lem:circle} reduces to Lemma~\ref{lem:chord}. The equation \(\cR_{\lambda_\alpha}Z^\circ=0\) can also be checked directly from (PDE) and (COV) by the chain rule.

\subsection{The local law}

\begin{lemma}[Local law]\label{lem:L}
Let \(z\in\X\) and \(k\in\{1,2,3\}\). Under \(\PP_z\), the curve \(\eta_k\), parametrized by radial capacity seen from \(0\), is, up to its lifetime \(T_k\), the radial Loewner chain \eqref{eq:radial-law} with \(Z^\circ=Z^\circ_\alpha\), started from \(a_k\), with the other five marks as the points \(V_j\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:relabel} we may take \(k=1\). Fix a point \(p\) of the open arc from \(b_3\) to \(a_1\), and a M\"obius map \(\varphi_p:\D\to\HH\) with \(\varphi_p(p)=\infty\). It keeps the order \(x_1<\dots<x_6\) of the images of the marks. By conformal invariance \cite[Definition~3.4]{flpw}, \(\varphi_p(\eta_1)\) is the first curve of the global \(3\)-\(\SLE_\kappa\) in \((\HH;x)\). By \cite[Theorem~3.2(2)]{flpw}, its law is that of the Loewner chain associated with \(Z_\alpha\) from \(x_1\). The proof of that theorem \cite[Section~4.8, p.~66]{flpw} identifies the law, in the case \(\{1,2^\flat\}\in\alpha\) with \(\Omega=\HH\), up to the hitting time \(\tau_\epsilon\) of the \(\epsilon\)-neighbourhood of \((x_2,+\infty)\), for every \(\epsilon>0\). Here \(\flat=1\), and \(\tau_\epsilon\) increases to the hitting time of \([x_2,+\infty)\) as \(\epsilon\downarrow0\), which is the lifetime of the chain. By Lemma~\ref{lem:circle}, the radial driving function \(W\) of \(\eta_1\), which is a function of the curve and not of \(p\), is such that
\[
 B_t=\kappa^{-1/2}\Bigl(W_t-W_0-\int_0^t\kappa\,\partial_w\log Z^\circ_\alpha(W_u,V_u)\,du\Bigr)
\]
is a Brownian motion on \([0,T^{(p)})\).

Now let \(p_n\to b_3\) along that arc. If \(t<T_1\), the curve \(\eta_1[0,t]\) does not contain \(b_3\), so its intersection with the closed arc from \(b_3\) to \(a_1\) is a compact set at positive distance from \(b_3\). For large \(n\) the point \(p_n\) lies between \(b_3\) and this set, and it is not swallowed, so \(t<T^{(p_n)}\). Hence \(T^{(p_n)}\uparrow T_1\), monotonically by the remark after Lemma~\ref{lem:circle}. For each \(n\), \(B\) stopped at \(T^{(p_n)}\) is a stopped Brownian motion, so by L\'evy's characterization \(B\) is a Brownian motion on \([0,T_1)\), and \eqref{eq:radial-law} holds up to \(T_1\). For \(k=2,3\) apply the same argument to the relabelled polygon (Lemma~\ref{lem:relabel}), with \(p\) in the arc preceding \(a_k\).
\end{proof}

\subsection{Proof of Lemma~\ref{lem:M}}

By Lemma~\ref{lem:product} with \(n=5\) and Lemma~\ref{lem:circle}, \(\cR_{\lambda_6}Z_6=0\) and \(\cR_{\lambda_\alpha}Z^\circ_\alpha=0\). This holds with any of the marks \(a_k\) as first variable, because \(Z_6\) is symmetric and \(Z^\circ_\alpha\) is invariant under the relabelling (Lemma~\ref{lem:relabel}). Write \(\cA=\frac\kappa2\partial_w^2+\sum_j\cot_2(v_j-w)\partial_{v_j}\) and \(U=\frac h2\sum_j\csc_2^2(v_j-w)\), so that \(\cA Z_6=(U-\lambda_6)Z_6\) and \(\cA Z^\circ_\alpha=(U-\lambda_\alpha)Z^\circ_\alpha\). By Lemma~\ref{lem:L}, the generator of the configuration process along \(\eta_k\) is \(\cL=\cA+\kappa(\partial_w\log Z^\circ_\alpha)\partial_w\), and for \(G=Z_6/Z^\circ_\alpha\)
\[
 \cA G=\frac{\cA Z_6}{Z^\circ_\alpha}-\frac{Z_6\,\cA Z^\circ_\alpha}{(Z^\circ_\alpha)^2}-\kappa\frac{\partial_wZ^\circ_\alpha}{Z^\circ_\alpha}\,\partial_wG .
\]
So \(\cL G=(U-\lambda_6)G-(U-\lambda_\alpha)G=-(\lambda_6-\lambda_\alpha)G\), and
\[
 \lambda_6-\lambda_\alpha=\frac{140-(\kappa-6)(\kappa-2)}{8\kappa}=\frac{128+8\kappa-\kappa^2}{8\kappa}=\frac{(16-\kappa)(\kappa+8)}{8\kappa}=\alpha_6 .
\]
Hence \(M\) is a local martingale. For \eqref{eq:supermart}, let \(T^n\) be the first time \(t\ge n\) or two of the six points of \(Z_t\) are within angle \(1/n\). The function \(G\) is bounded on the configurations with all gaps at least \(1/n\), so \(M_{t\wedge T^n}\) is a bounded martingale, \(\E[M_{\tau\wedge T^n}]=G(z)\), and \(T^n\uparrow T_k\), since the gaps are continuous and positive before \(T_k\) and some gap tends to \(0\) at \(T_k\). Fatou's lemma applied to \(\mathbf 1_{\{\tau<T^n\}}M_\tau\le M_{\tau\wedge T^n}\) gives \eqref{eq:supermart}. \qed

\medskip
Two checks of the exponents. For two curves, \(\lambda_4-\lambda_\alpha=(60-(\kappa-6)(\kappa-2))/(8\kappa)=(12-\kappa)(\kappa+4)/(8\kappa)\), which is Zhan's exponent \(\alpha_0\) \cite[(1.1)]{zhan}, and \(e^{\alpha_0m}G\) is his martingale \(M_{ch\to c4}\) \cite[(3.36)]{zhan}. For \(N\) curves, \(\lambda_{2N}-\lambda_\alpha=(16N^2-(\kappa-4)^2)/(8\kappa)\), which is \(\alpha_{2N}(\kappa)\), the exponent of Feng, Wu and Yang \cite[(1.8)]{fwy}.

\section{Stopping the three curves at a circle}\label{sec:stopping}

This section proves Proposition~\ref{prop:S}. The main point is a domain Markov property of the global \(3\)-\(\SLE_\kappa\) at the stopping times of Section~\ref{sec:thmB} (Lemma~\ref{lem:D}). Its proof uses Zhan's uniqueness theorem in the slit domains \(U^{(k)}\), which requires that almost surely no curve passes through a mark or a stopped tip of another curve. We prove this first.

\subsection{Prime ends and boundary points}

Recall that a chordal \(\SLE_\kappa\) in a simply connected domain \(D\) with locally connected boundary, from a prime end \(a\) to a prime end \(b\), is \(f\circ\gamma\), where \(\gamma\) is a chordal \(\SLE_\kappa\) in \(\HH\) from \(0\) to \(\infty\) and \(f:\HH\to D\) is conformal with \(f(0)=a\) and \(f(\infty)=b\). Since \(\partial D\) is locally connected, \(f\) extends continuously to the closure, and \(f\circ\gamma\) lies in \(\overline D\) \cite[Section~2.2, p.~3]{zhan23}. We also use Torhorst's theorem: a complementary component of a locally connected continuum in the sphere has locally connected boundary.

\begin{lemma}[Prime-end count]\label{lem:theta}
Let \(D\) be a bounded simply connected domain with locally connected boundary, let \(f:\D\to D\) be a Riemann map, extended continuously to \(\overline\D\), and let \(y\in\partial D\). Suppose that for some \(\epsilon>0\) the set \((\partial D\cap B(y,\epsilon))\setminus\{y\}\) is contained in the union of two connected sets \(S_1,S_2\subset\C\setminus(D\cup\{y\})\). Then \(f^{-1}(y)\) has at most two points.
\end{lemma}

\begin{proof}
Suppose that \(\zeta_1,\zeta_2,\zeta_3\in\partial\D\) were distinct with \(f(\zeta_i)=y\). The radii \([0,\zeta_i]\) map to a theta-shaped set \(T=f\bigl(\bigcup_i[0,\zeta_i]\bigr)\cup\{y\}\subset D\cup\{y\}\), whose complement has three faces. Let \(A_i\) be the arc of \(\partial\D\) between the two \(\zeta\)'s other than \(\zeta_i\). The face opposite \(f([0,\zeta_i])\) contains \(f(A_i)\setminus\{y\}\). By the theorem of F.~and M.~Riesz, \(f\) is not constant on any arc, so \(f(A_i)\) contains points of \(\partial D\setminus\{y\}\) arbitrarily close to \(y\). Hence each of the three faces meets \((\partial D\cap B(y,\epsilon))\setminus\{y\}\subset S_1\cup S_2\). But \(S_1\) and \(S_2\) are connected and disjoint from \(T\), so each lies in a single face. This is a contradiction.
\end{proof}

\begin{lemma}[Boundary points are avoided]\label{lem:bdry}
Let \(\gamma\) be a chordal \(\SLE_\kappa\) in \(\HH\) from \(0\) to \(\infty\).
\begin{enumerate}
\item For every \(x'\in\R\setminus\{0\}\), almost surely \(x'\notin\gamma\).
\item Let \(D\) be a simply connected domain with locally connected boundary, let \(f:\HH\to D\) be conformal and extended continuously to \(\overline\HH\), as in the first paragraph of this subsection, and let \(q\in\partial D\) be such that \(f^{-1}(q)\) is a finite subset of \(\R\setminus\{0\}\). Then almost surely the chordal \(\SLE_\kappa\) \(f\circ\gamma\) does not pass through \(q\).
\end{enumerate}
\end{lemma}

\begin{proof}
1. Let \(c=\PP[1\in\gamma]\). By scaling, \(\PP[x'\in\gamma]=c\) for every \(x'>0\), and by reflection for every \(x'<0\). Fix \(\varepsilon\in(0,1/3]\), and let \(A_\varepsilon\) be the event that \(\gamma\) meets the open semicircle \(C(1;\varepsilon)=\{1+\varepsilon e^{i\vartheta}:0<\vartheta<\pi\}\). By \cite[Corollary~5.1, p.~8]{ak}, \(\PP[A_\varepsilon]\le C\varepsilon^{8/\kappa-1}\).

Suppose that \(1\in\gamma\), first hit at time \(s\), and that \(A_\varepsilon\) fails. Let \(u=\sup\{t<s:|\gamma(t)-1|\ge\varepsilon\}\). Then \(\gamma(u)\) lies on the closed semicircle of radius \(\varepsilon\) at \(1\), so it is a point of \(C(1;\varepsilon)\) or one of the points \(1\pm\varepsilon\). The first is excluded, since \(A_\varepsilon\) fails. The point \(1+\varepsilon\) is excluded as well: otherwise \(1\in K_u\setminus\gamma[0,u]\) and \(1\notin\overline{\HH\setminus K_u}\), so \(1\) is never hit. Hence \(\gamma\) visits \(1-\varepsilon\) before \(s\). Let \(\sigma\) be the first hitting time of \(1-\varepsilon\). At time \(\sigma\) the point \(1\) is neither hit nor swallowed: had it been swallowed, \(1-\varepsilon\) would have been swallowed too and could not be hit at \(\sigma\). By the domain Markov property at \(\sigma\), translation and scaling, \(\PP[1\in\gamma[\sigma,\infty)\mid\mathcal F_\sigma]=c\) on \(\{\sigma<\infty\}\). Hence
\[
 c\le\PP[A_\varepsilon]+c\,\PP[1-\varepsilon\in\gamma]\le C\varepsilon^{8/\kappa-1}+c^2 .
\]
Letting \(\varepsilon\to0\) gives \(c\le c^2\), so \(c\in\{0,1\}\). Finally \(c<1\). The domain \(\HH\setminus\overline B(1,1/2)\) is simply connected with locally connected boundary and shares the prime ends \(0\) and \(\infty\) with \(\HH\), so by \cite[Proposition~2.1, p.~3]{zhan23} the curve \(\gamma\) avoids \(\overline B(1,1/2)\) with positive probability. Hence \(c=0\).

2. The curve \(f\circ\gamma\) passes through \(q\) if and only if \(\gamma\) hits \(f^{-1}(q)\). This is a finite subset of \(\R\setminus\{0\}\), so item~1 and a union bound conclude.
\end{proof}

\subsection{Marks are avoided}

\begin{lemma}[Marks]\label{lem:marks}
Let \(z\in\X\). Under \(\PP_z\), almost surely no curve passes through a mark of another curve. Moreover, for \(j\ne k\) the curve \(\eta_j\) does not meet the closed free arc \(\overline{I}_k\).
\end{lemma}

\begin{proof}
Let \(B'\) be the event that no curve passes through a mark of another curve. Let \(P_1,P_2,P_3\) be the resampling kernels of \cite[Definition~3.1]{flpw}: \(P_j\) resamples \(\eta_j\) as the chordal \(\SLE_\kappa\) from \(a_j\) to \(b_j\) in the component of the complement of the other two curves that has \(a_j,b_j\) on its boundary. Then \(\PP_zP_j=\PP_z\). Let \(Q=P_1P_2P_3\).

\emph{(a) \(B'\) is absorbing.} On \(B'\) the other curves are at positive distance from \(a_j\), so \(a_j\) is a single prime end of the domain of \(\eta_j\). Hence, \(\PP_z\)-almost surely on \(B'\), the curve \(\eta_j\) visits \(a_j\) only at time \(0\), since chordal \(\SLE_\kappa\) with \(\kappa<8\) does not return to its starting point, and it visits \(b_j\) only at its end. When \(\eta_i\), \(i\ne j\), is resampled, the boundary of its domain near \(a_j\) consists of the two arcs of \(\partial\D\) at \(a_j\) and the initial strand of \(\eta_j\). Lemma~\ref{lem:theta} applies with \(S_1=(\C\setminus\D)\setminus\{a_j\}\), which contains both arcs of \(\partial\D\) at \(a_j\), and with \(S_2\) the initial strand of \(\eta_j\) without \(a_j\). So \(a_j\) corresponds to at most two prime ends of that domain, and each is avoided almost surely by Lemma~\ref{lem:bdry}(2). The same holds at \(b_j\). Hence \(P_i(\cdot,B')=1\) on \(B'\), for each \(i\).

\emph{(b) Positivity.} For \(\PP_z\)-almost every configuration, \(Q(\cdot,B')>0\). Indeed, resample \(\eta_1\), \(\eta_2\), \(\eta_3\) in turn inside thin tubes that join each curve's own two prime ends and avoid small discs around the four marks of the other two curves. Each of these events has positive probability by \cite[Proposition~2.1]{zhan23}.

\emph{(c) Conclusion.} By (a), \(\PP_z(B'^c)=\PP_zQ(B'^c)=\int_{B'^c}Q(\eta,B'^c)\,d\PP_z(\eta)\). By (b) the integrand is less than \(1\), so \(\PP_z(B'^c)=0\).

Finally, if \(\eta_j\) met the open arc \(I_k\), \(k\ne j\), at a point \(q\), then the part of \(\eta_j\) from \(a_j\) to \(q\) would separate \(a_k\) from \(b_k\). This is excluded by the definition of \(X^\alpha_0\) \cite[(3.3)]{flpw}. The endpoints of \(I_k\) are avoided on \(B'\).
\end{proof}

\subsection{Resampling after a stopping time}

Fix \(z\in\X\) and \(0<\rho<1\), and use the construction of Section~\ref{sec:thmB}. On \(D_1\), the marks \(a_2,b_2,a_3,b_3,b_1\) lie on \(\partial U^{(1)}\) and not on \(\eta_1[0,\tau_1]\), by Lemma~\ref{lem:marks}. The component of \(\D\setminus(\eta_1\cup\eta_3)\) that has \(a_2,b_2\) on its boundary is a connected subset of \(\D\setminus\eta_1[0,\tau_1]\) containing points near \(a_2\). So it lies in \(U^{(1)}\), and \(\eta_2\subset\overline{U^{(1)}}\). The same holds for \(\eta_3\) and for \(\eta_1[\tau_1,\infty)\). Moreover:
\begin{itemize}
\item Given \(\eta_2,\eta_3\), the curve \(\eta_1\) is a chordal \(\SLE_\kappa\) from \(a_1\) to \(b_1\) in a domain \(D'_1\), and \(\tau_1\) is a stopping time of \(\eta_1\). By the domain Markov property of chordal \(\SLE\), given also \(\eta_1[0,\tau_1]\), the rest of \(\eta_1\) is a chordal \(\SLE_\kappa\) from \(\eta_1(\tau_1)\) to \(b_1\) in the component of \(D'_1\setminus\eta_1[0,\tau_1]\) with these two points on its boundary. This is the component of \(U^{(1)}\setminus(\eta_2\cup\eta_3)\) with these two points on its boundary.
\item Given \(\eta_1\) (hence \(\eta_1[0,\tau_1]\) and the rest of \(\eta_1\)) and \(\eta_3\), the curve \(\eta_2\) is a chordal \(\SLE_\kappa\) in the component of \(\D\setminus(\eta_1\cup\eta_3)\) with \(a_2,b_2\) on its boundary. This is the corresponding component of \(U^{(1)}\setminus(\eta_1[\tau_1,\infty)\cup\eta_3)\). The same holds for \(\eta_3\).
\end{itemize}
Thus a regular conditional law of \((\eta_1[\tau_1,\infty),\eta_2,\eta_3)\) given \(\eta_1[0,\tau_1]\) has, for almost every \(\eta_1[0,\tau_1]\) in \(D_1\), the resampling property in the polygon \((U^{(1)};\eta_1(\tau_1),b_1,a_2,b_2,a_3,b_3)\). The same holds at stages~2 and~3.

\begin{lemma}[The other curves avoid a stopped tip]\label{lem:D0}
On \(D_1\), let \(\nu\) be a regular conditional law of \((\eta'_1,\eta_2,\eta_3):=(\eta_1[\tau_1,\infty),\eta_2,\eta_3)\) given \(\eta_1[0,\tau_1]\), and let \(y=\eta_1(\tau_1)\), so \(|y|=\rho<1\). Then \(\nu\)-almost surely \(y\notin\eta_2\cup\eta_3\). At stages~2 and~3 the same holds for the event that no curve passes through a tip other than its own starting point (there are two or three tips), with the same proof.
\end{lemma}

\begin{proof}
\emph{(a) Invariance.} For \(j=1,2,3\) let \(P_j\) be the kernel that resamples the \(j\)-th curve as a chordal \(\SLE_\kappa\): for \(j=1\), from \(y\) to \(b_1\) in the component of \(D'_1\setminus\eta_1[0,\tau_1]\) given by the domain Markov property of chordal \(\SLE\); for \(j=2,3\), in the component of \(U^{(1)}\setminus(\text{other two curves})\) that has the fixed marks \(a_j,b_j\) on its boundary. These kernels are defined for \(\nu\)-almost every configuration: for \(j=1\) always, and for \(j=2,3\) whenever the other curves avoid the fixed marks, which holds almost surely by Lemma~\ref{lem:marks}. The two items preceding the lemma show that \(\nu P_j=\nu\) for \(j=1,2,3\). Let \(Q=P_2P_3\), so that \(\nu Q=\nu\).

\emph{(b) The tip is visited once by \(\eta_1\).} By the definition of \(\tau_1\), \(y\notin\eta_1[0,\tau_1)\). Under \(\nu\), \(\eta'_1\) is a chordal \(\SLE_\kappa\) from \(y\), which almost surely does not return to its starting point since \(\kappa<8\). So, \(\nu\)-almost surely, for every \(\delta'>0\) the compact set \(\eta_1[0,\tau_1-\delta']\cup\eta_1[\tau_1+\delta',\infty)\) does not contain \(y\).

\emph{(c) At most two prime ends.} Let \(B=\{y\notin\eta_2\cup\eta_3\}\), and take a configuration in \(B\). Let \(\Omega_2\) be the resampling domain of \(P_2\). Near \(y\), the boundary of \(\Omega_2\) lies in the strand \(\sigma=\eta_1[\tau_1-\delta',\tau_1+\delta']\), since \(\eta_3\), \(\partial\D\) and the rest of \(\eta_1\) are at positive distance from \(y\). Lemma~\ref{lem:theta} applies with the connected sets \(S_1=\eta_1[\tau_1-\delta',\tau_1)\) and \(S_2=\eta_1(\tau_1,\tau_1+\delta']\). So \(y\) corresponds to at most two prime ends of \(\Omega_2\). Each of them is a fixed boundary point other than the prime ends \(a_2\) and \(b_2\), and a chordal \(\SLE_\kappa\) avoids it almost surely by Lemma~\ref{lem:bdry}(2). Hence \(P_2(\cdot,B)=1\) on \(B\). Likewise \(P_3(\cdot,B)=1\) on \(B\), so \(Q(\cdot,B)=1\) on \(B\), \(\nu\)-almost everywhere.

\emph{(d) Positivity.} For every configuration, \(Q(\cdot,B)>0\). Since \(y\notin\Omega_2\), there is a Jordan subdomain \(D'\subset\Omega_2\) that shares the prime ends \(a_2,b_2\) and avoids \(\overline B(y,\epsilon)\) for some \(\epsilon>0\): a thin tube between neighbourhoods of \(a_2\) and \(b_2\), where \(\Omega_2\) coincides with \(\D\). By \cite[Proposition~2.1]{zhan23}, \(P_2(\cdot,\{y\notin\eta_2\})>0\). Given such an \(\eta_2\), the same proposition applied to \(P_3\) gives positive probability to \(\{y\notin\eta_3\}\), with \(\eta_2\) unchanged.

\emph{(e) Conclusion.} By (c), \(\nu(B^c)=\nu Q(B^c)=\int_{B^c}Q(\eta,B^c)\,\nu(d\eta)\). By (d), \(Q(\eta,B^c)<1\) everywhere, so \(\nu(B^c)=0\).
\end{proof}

On \(B\) the tip has a neighbourhood free of the other curves, and the fixed marks are avoided almost surely. So \(\nu\) is a multiple \(\SLE_\kappa\) in \(U^{(1)}\) in the sense of \cite[Section~2.3, pp.~3--4]{zhan23}: the conditional law of each curve given the others is a chordal \(\SLE_\kappa\) between its two endpoints in the component of the complement of the other curves that contains neighbourhoods of both endpoints.

\subsection{The domain Markov property}

\begin{lemma}[Domain Markov property]\label{lem:D}
On \(D_1\), conditionally on \(\eta_1[0,\tau_1]\), the curves \(\eta_1[\tau_1,\infty)\), \(\eta_2\) and \(\eta_3\) have the joint law of the pushforward of \(\PP_{z^{(1)}}\) under \((g^{(1)})^{-1}\). Here \((g^{(1)})^{-1}\) extends continuously to \(\overline\D\) by Carath\'eodory's theorem, since \(\partial U^{(1)}\) is locally connected. The same holds at stages~2 and~3. In particular, on \(D\), conditionally on the three pieces \(\eta_k[0,\tau_k]\), the three remaining curves have the law of the pushforward of \(\PP_{z^{(3)}}\) under \((g^{(3)})^{-1}\).
\end{lemma}

The lemma is stated as a pushforward so that \(g^{(k)}\) is never applied to curves.

\begin{proof}
By the discussion preceding Lemma~\ref{lem:D0}, a regular conditional law of \((\eta_1[\tau_1,\infty),\eta_2,\eta_3)\) given \(\eta_1[0,\tau_1]\) has, for almost every \(\eta_1[0,\tau_1]\) in \(D_1\), the resampling property in the polygon \((U^{(1)};\eta_1(\tau_1),b_1,a_2,b_2,a_3,b_3)\). The domain \(U^{(1)}\) is simply connected, and its boundary is locally connected, since \(U^{(1)}\) is a complementary component of the locally connected continuum \(\partial\D\cup\eta_1[0,\tau_1]\). By Lemma~\ref{lem:D0} and Lemma~\ref{lem:marks}, the conditional law is in the class of \cite[Section~2.3]{zhan23}: each mark, the tip included, has a neighbourhood in the conditional domain of its curve. By \cite[Theorem~4.2, p.~11]{zhan23}, the multiple \(\SLE_\kappa\) law with this link pattern in this polygon is unique. By conformal invariance it is the pushforward of \(\PP_{z^{(1)}}\) under \((g^{(1)})^{-1}\). Stages~2 and~3 are the same statement applied to \(\PP_{z^{(1)}}\) and \(\PP_{z^{(2)}}\).
\end{proof}

This is the three-curve form of the domain Markov property that Zhan states for two curves \cite[p.~9 and Lemma~6.1]{zhan}, with the same proof, supplemented by Lemma~\ref{lem:D0}.

\subsection{Topology}

The next lemma is the three-curve form of an argument in Zhan's proof of \cite[Theorem~1.1, p.~38]{zhan}: if both curves come close to the centre, their pieces up to the hitting time of a circle cannot disconnect the remaining marks from the centre.

\begin{lemma}[All curves close implies \(D\)]\label{lem:T}
Let \(0<r<\rho\). Almost surely, if every \(\eta_k\) meets \(\overline B(0,r)\), then \(D\) occurs.
\end{lemma}

\begin{proof}
Suppose that \(D_1\) fails. If \(\tau_1=\infty\), then \(\eta_1\) misses \(\overline B(0,\rho)\). Otherwise \(T_1\le\tau_1<\infty\). The set \(\eta_1[0,T_1]\) does not meet \(B(0,\rho)\), so \(B(0,\rho)\) lies in the component \(U\) of \(0\) in \(\D\setminus\eta_1[0,T_1]\). Some mark \(x\in\{b_1,a_2,b_2,a_3,b_3\}\) is in the hull, and \(x\notin\eta_1[0,T_1]\): for \(x\ne b_1\) by Lemma~\ref{lem:marks}, and if \(x=b_1\) were on the curve, the curve would have ended without reaching \(\overline B(0,\rho)\). So the points of \(\D\) near \(x\) lie in a component \(V\ne U\) of \(\D\setminus\eta_1[0,T_1]\). Let \(\eta'\) be the curve that ends at \(x\): \(\eta_j\) if \(x\in\{a_j,b_j\}\) with \(j\ne1\), or \(\eta_1[T_1,\infty)\) if \(x=b_1\). Given the other curves, \(\eta'\) is a chordal \(\SLE_\kappa\) in a domain \(C\) that is connected, disjoint from \(\eta_1[0,T_1]\), and contains points near \(x\). So \(C\subset V\) and \(\eta'\subset\overline V\). Since \(V\) is open and disjoint from the open set \(U\supset B(0,\rho)\), the closure \(\overline V\) does not meet \(B(0,\rho)\), hence not \(\overline B(0,r)\). So \(\eta'\) misses \(\overline B(0,r)\). If \(\eta'=\eta_1[T_1,\infty)\), the first part \(\eta_1[0,T_1]\) misses it too.

Stages~2 and~3 are the same argument inside \(U^{(1)}\) and \(U^{(2)}\), with the marks of those stages. A mark \(\eta_i(\tau_i)\) of an earlier stage is the starting point of the rest of \(\eta_i\). By Lemma~\ref{lem:D0} it is almost surely not on the later curves, so the points near it lie in a single component, as required.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:S}}

1. By Lemmas~\ref{lem:L} and~\ref{lem:M} for \(\eta_1\) under \(\PP_z\) and the stopping time \(\tau_1\), whose radial time is \(t_1\),
\(\E_z\bigl[\mathbf 1_{D_1}e^{\alpha_6t_1}G(z^{(1)})\bigr]\le G(z)\). By Lemma~\ref{lem:D}, on \(D_1\) and given \(\eta_1[0,\tau_1]\), we may realize the remaining curves as the image under \((g^{(1)})^{-1}\) of a \(\PP_{z^{(1)}}\)-distributed triple \((\eta'_1,\eta'_2,\eta'_3)\). Stop \(\eta'_2\) at its hitting time of the closed set \(\{w\in\overline\D:(g^{(1)})^{-1}(w)\in\overline B(0,\rho)\}\). This set is not contained in \(\D\), since the tip lies on \(\partial B(0,\rho)\). The hitting time is a stopping time for \(\eta'_2\), its radial time is \(t_2\), and the lifetime of \(\eta'_2\) corresponds to \(T_2\). Everything used below is a functional of the pushforward. Lemma~\ref{lem:M} for the second curve, which applies by Lemma~\ref{lem:relabel}, gives
\[
 \E_z\bigl[\mathbf 1_{D_2}e^{\alpha_6t_2}G(z^{(2)})\bigm|\eta_1[0,\tau_1]\bigr]\le\mathbf 1_{D_1}G(z^{(1)}).
\]
The third stage is the same. Multiplying out, \(\E_z\bigl[\mathbf 1_De^{\alpha_6t_\Sigma}G(z^{(3)})\bigr]\le G(z)\), and \eqref{eq:koebe} gives item~1.

2. By Lemma~\ref{lem:T}, the event in the definition of \(f(z,r)\) is contained in \(D\), up to a null set. On \(D\) the pieces \(\eta_k[0,\tau_k]\) do not meet \(\overline B(0,r)\), so each remaining curve must meet \(\overline B(0,r)\). By the Schwarz lemma applied to \(w\mapsto g^{(3)}(\rho w)\), \(g^{(3)}(\overline B(0,r))\subset\overline B(0,r/\rho)\). By Lemma~\ref{lem:D}, the conditional probability, given the three pieces, that the three remaining curves meet \(\overline B(0,r)\) is a measurable function of the pieces, and it is at most \(f(z^{(3)},r/\rho)\le\psi(z^{(3)})\), which is measurable since \(\psi\) is continuous. Taking expectations gives item~2.

3. On \(D\), every \(\eta_k\) meets \(\overline B(0,\rho)\). \qed

\section{The pure partition function and bounds on \texorpdfstring{\(G\)}{G}}\label{sec:partition}

For two pairs of points \(\{p_1,q_1\}\) and \(\{p_2,q_2\}\), Zhan's unoriented cross-ratio is \cite[(2.5)]{zhan26}
\[
 C_{\{p_1,q_1\},\{p_2,q_2\}}=\min\Bigl\{\frac{|p_1-p_2||q_1-q_2|}{|p_1-q_2||q_1-p_2|},\ \frac{|p_1-q_2||q_1-p_2|}{|p_1-p_2||q_1-q_2|}\Bigr\}.
\]
For the three links of \(\alpha\), let \(r_1,r_2,r_3\) be the cross-ratios of the pairs of links \((1,2)\), \((2,3)\) and \((3,1)\), in the order of \cite[(2.24)]{zhan26}. Every use of them below is symmetric in \(r_1,r_2,r_3\).

\begin{lemma}[The neighbour partition function]\label{lem:Z}
There are \(0<c_F\le C_F<\infty\) and \(c_\alpha>0\), depending only on \(\kappa\), such that for all \(x\in\fX_6\)
\[
 Z_\alpha(x)=c_\alpha\prod_{k=1}^3|x_{a_k}-x_{b_k}|^{-2h}\,(r_1r_2r_3)^{2/\kappa}\,F(r_1,r_2,r_3),\qquad c_F\le F\le C_F,
\]
where \(r_1,r_2,r_3\in(0,1)\) are the cross-ratios above.
\end{lemma}

\begin{proof}
Let \(\hat Z\) be the function of \cite[Corollary~6.14, p.~92]{zhan26} for the neighbour pattern \(\alpha=\{\{1,2\},\{3,4\},\{5,6\}\}\), defined by \cite[(2.24)]{zhan26}. By that corollary and \cite[Theorem~2.1(ii)--(iv), p.~11]{zhan26}, \(\hat Z\) has the displayed form with a function \(F\) that extends continuously to \([0,1]^3\), it is positive, and it satisfies (PDE), (COV) and (ASY) for \(N=3\), the limits in (ASY) being the two-link functions \cite[(2.4)]{zhan26}. The range \(\kappa\in(4,8)\) corresponds to \(\beta=4/\kappa\in(\frac12,1)\), which is covered by \cite[Theorem~6.1]{zhan26} for \(\kappa\le6\) and \cite[Theorem~6.13]{zhan26} for \(\kappa>6\).

\emph{\(F\) is bounded above and below.} The function \(F\) is continuous on the compact cube. It is positive on the boundary of the cube, as in the proof of \cite[Corollary~6.14]{zhan26}. On the faces \(\{r_\ell=1\}\), \cite[(4.5) and (6.2)]{zhan26} express \(F\) as a product of values \(f_\beta(r_j)>0\), where \(f_\beta(1)=\Gamma(2\beta)\Gamma(2\beta-1)/(\Gamma(3\beta-1)\Gamma(\beta))>0\) for \(\beta>1/2\). On the faces \(\{r_\ell=0\}\), \cite[Proposition~4.2(ii), p.~45]{zhan26} gives positivity. In the open cube, \(F>0\) because \(\hat Z>0\) and the cross-ratio map is onto \((0,1)^3\), which we now check. Normalize \(x_1=0\), \(x_2=1\), \(x_6=\infty\), and put \(u=1/x_3>v=1/x_4>w=1/x_5\). Then
\[
 r_{13}=\frac{x_5-1}{x_5},\qquad r_{12}=\frac{1-u}{1-v},\qquad r_{23}=\frac{u(v-w)}{v(u-w)}.
\]
Given \((r_{12},r_{23},r_{13})\in(0,1)^3\), put \(w=1-r_{13}\) and \(u=1-r_{12}(1-v)\). As \(v\) runs over \((w,1)\), the point \(u\) stays in \((v,1)\), and \(r_{23}\) varies continuously from \(0\) to \(1\). So every target is attained. Hence \(F>0\) on the compact cube, and \(c_F=\min F>0\).

\emph{Power-law bound.} Since \(r_\ell\le1\), \(|\hat Z(x)|\le c_\alpha C_F\prod_k|x_{a_k}-x_{b_k}|^{-2h}\). With \(p_0=\max(2|h|,1)\), each factor \(|x_{a_k}-x_{b_k}|^{-2h}\) is at most \(|x_{a_k}-x_{b_k}|^{\mu(p_0)}\), and the factors \(|x_j-x_i|^{\mu_{ij}(p_0)}\) of the other pairs are at least \(1\), where \(\mu_{ij}(p_0)=p_0\) if \(|x_j-x_i|>1\) and \(-p_0\) if \(|x_j-x_i|<1\). So \(\hat Z\) satisfies (PLB) \cite[p.~10]{flpw}.

\emph{Identification.} The two-link functions \cite[(2.4)]{zhan26} are the pure partition functions for \(N=2\): they satisfy (PDE), (COV), (ASY) with \(Z_{\{1,2\}}=(x_2-x_1)^{-2h}\), and (PLB) because the hypergeometric factor is bounded, so \cite[Lemma~2.11, p.~33]{flpw} with \(N=2\) identifies them. Hence \(\hat Z-Z_\alpha\) satisfies (PDE), (COV) and (PLB), and it has vanishing asymptotics for every pair of adjacent points. By \cite[Lemma~2.11]{flpw}, \(\hat Z=Z_\alpha\).
\end{proof}

For the neighbour pattern with marks in the order \(a_1,b_1,a_2,b_2,a_3,b_3\), the cross-ratio of the links \(j\ne k\) is
\[
 r_{jk}=\frac{|b_j-a_k|\,|a_j-b_k|}{|a_j-a_k|\,|b_j-b_k|}\in(0,1).
\]
Indeed, on the line, \((a_k-a_j)(b_k-b_j)-(b_k-a_j)(a_k-b_j)=(b_j-a_j)(b_k-a_k)>0\) for \(j<k\), and on the circle the same holds by M\"obius invariance.

\begin{proof}[Proof of Lemma~\ref{lem:G}]
Up to a constant, \(Z_6\) is the product of the chords between the six marks raised to the power \(2/\kappa\):
\[
 Z_6\propto\prod_k|a_k-b_k|^{2/\kappa}\prod_{j<k}\bigl(|a_j-a_k|\,|b_j-b_k|\,|a_j-b_k|\,|b_j-a_k|\bigr)^{2/\kappa},
\]
fifteen chords in all. So \(Z_6/(r_{12}r_{13}r_{23})^{2/\kappa}\) is proportional to \(\prod_k|a_k-b_k|^{2/\kappa}\prod_{j<k}(|a_j-a_k||b_j-b_k|)^{4/\kappa}\). By Lemma~\ref{lem:Z}, transferred to the circle as in Section~\ref{sec:martingale}, and since \(2/\kappa+2h=(8-\kappa)/\kappa\), we get \(G=\Pi/(c\,F)\) for a constant \(c>0\). This gives the two-sided bound, and \(\Pi\le2^{p}\) since every chord is at most \(2\).

For \eqref{eq:Glower}: each of the nine chords in \(\Pi\) joins two marks that have a whole free arc on each side. For \(a_k,b_k\) the two arcs are \(I_k\) and its complement, which contains the other free arcs. For \(a_j,a_k\), the arc from \(a_j\) to \(a_k\) contains \(I_j\), and the arc from \(a_k\) to \(a_j\) contains \(I_k\). For \(b_j,b_k\), the arc from \(b_j\) to \(b_k\) contains \(I_k\), and the other contains \(I_j\). So each chord is at least \(2\sin(m(z)/2)\ge\frac2\pi m(z)\), using \(m(z)\le2\pi/3\). The exponents add up to \(3\cdot\frac{8-\kappa}\kappa+6\cdot\frac4\kappa=p\).
\end{proof}

Only \(F\le C_F\) is used for \eqref{eq:Glower}, and \(F\ge c_F\) is used only for \(\sup G<\infty\). The bound \eqref{eq:Glower} does not see the wired arcs: \(G\) stays bounded below when a target \(b_k\) approaches the next starting point \(a_{k+1}\). This is why Zhan's formula is needed here. The general upper bound \cite[(5.3), p.~68]{flpw}, stated there for \(\kappa\le6\), bounds \(Z_\alpha\) on \(\HH\) by \(\prod_k|x_{a_k}-x_{b_k}|^{-2h}\). It does not capture the vanishing of \(Z_\alpha\) when a target meets the next starting point, where \(Z_6\) vanishes too and \(G\) does not.

\section{Confinement near a short free arc}\label{sec:confinement}

Throughout this section \(s:=1-\kappa/8\in(0,\frac12)\) and \(\theta_0:=s/(12\pi^2)\). We first record a one-point estimate for chordal \(\SLE_\kappa\), then convert small modulus into small Hausdorff content, and then prove Proposition~\ref{prop:C} and Lemma~\ref{lem:AP}.

\subsection{A one-point estimate}

\begin{lemma}[One-point estimate]\label{lem:OP}
Let \(\gamma\) be a chordal \(\SLE_\kappa\) in \(\HH\) from \(0\) to \(\infty\). There is \(C_1<\infty\) such that for all \(w\in\HH\) and \(0<\varrho\le|w|/32\),
\[
 \PP\bigl[\gamma\cap\overline B(w,\varrho)\ne\emptyset\bigr]\le C_1\Bigl(\frac\varrho{|w|}\Bigr)^{s}.
\]
\end{lemma}

\begin{proof}
\emph{Case \(\Im w\ge4\varrho\).} Then \(\overline B(w,\varrho)\subset B(w,2\varrho)\) and \(2\varrho\le\Im w/2\). Beffara's estimate \cite[Proposition~4, p.~6]{beffara}, in the form restated by Alberts and Kozdron \cite[Proposition~3.1, p.~4]{ak} for \(0<\epsilon\le\Im z/2\), bounds the probability by
\[
 C\Bigl(\frac{2\varrho}{\Im w}\Bigr)^{1-\kappa/8}\Bigl(\frac{\Im w}{|w|}\Bigr)^{8/\kappa-1}\le C\Bigl(\frac{2\varrho}{|w|}\Bigr)^{s},
\]
because \(\frac8\kappa-1-\bigl(1-\frac\kappa8\bigr)=\frac{(8-\kappa)^2}{8\kappa}\ge0\) and \(\Im w\le|w|\). Beffara's proposition prints no range of \(\epsilon\); the range used is the one in the restatement of Alberts and Kozdron.

\emph{Case \(\Im w<4\varrho\).} Put \(x=\Re w\). Then \(|x|\ge|w|-4\varrho\ge\frac78|w|\), and by reflection symmetry we may assume \(x>0\). Every point of \(\overline B(w,\varrho)\cap\overline\HH\) is within \(5\varrho\) of \(x\), and \(5\varrho\le\frac5{28}x<\frac x3\). The curve starts outside the closed half-disc of radius \(5\varrho\) at \(x\). To enter the relatively open half-disc \(\{u\in\overline\HH:|u-x|<5\varrho\}\), it must meet the open semicircle \(C(x;5\varrho)\) or one of the points \(x\pm5\varrho\). By Lemma~\ref{lem:bdry}(1), the points \(x\pm5\varrho\) are almost surely not on \(\gamma\). By \cite[Corollary~5.1, p.~8]{ak} with \(\epsilon=5\varrho\le x/3\), the probability is at most \(C(5\varrho/x)^{8/\kappa-1}\le C'(\varrho/|w|)^{s}\), since \(5\varrho/x\le\frac{40}{7\cdot32}<1\) and \(8/\kappa-1\ge s\).
\end{proof}

\subsection{Small modulus gives small content}

For a domain \(S\) and sets \(E,K\), write \(\Gamma(E,K;S)\) for the family of curves in \(S\) that join \(E\) to \(K\), and \(\modu\Gamma\) for the modulus of a curve family. We use the following elementary facts \cite[Chapter~4]{ahlfors}, \cite[Sections~6--7]{vaisala}: monotonicity (if every curve of \(\Gamma_1\) contains a curve of \(\Gamma_2\), then \(\modu\Gamma_1\le\modu\Gamma_2\)), superadditivity over families carried by disjoint Borel sets, conformal invariance, and the value \(2\pi/\log(R/d)\) for the family of curves joining the two boundary circles of \(\{d<|w-a|<R\}\). We also use Frostman's lemma in the following form \cite[Theorem~8.8]{mattila}: for compact \(K\subset\R^2\) and \(s\in(0,1]\) there is a measure \(\nu\) on \(K\) with \(\nu(B(y,t))\le t^s\) for all \(y,t\) and \(\nu(K)\ge c_M\mathcal H^s_\infty(K)\), where \(\mathcal H^s_\infty\) is the Hausdorff content and \(c_M>0\) is absolute. The normalization of this lemma affects only the constant \(C_3\) below.

\begin{lemma}[Small modulus gives small content]\label{lem:PT}
Let \(S=\R\times(0,\pi)\), let \(K\subset S\) be compact, let \(s\in(0,1]\), and let \(\mu\) be an upper bound for \(\modu\Gamma(\R,K;S)\), where \(\R\) stands for the bottom line. If \(\mu\le s/(6\pi)\), then for every \(\epsilon>0\) there is a finite cover of \(K\) by discs \(B(w_i,r_i)\) with \(w_i\in K\), \(r_i\le1/40\) and
\[
 \sum_ir_i^{s}\le C_3\,e^{-s/(6\pi\mu)}+\epsilon,
\]
where \(C_3\) is an absolute constant.
\end{lemma}

\begin{proof}
For \(j\in\Z\) let \(K_j=K\cap([j,j+1]\times[0,\pi])\) and \(R_j=(j-4,j+5)\times(0,\pi)\).

\emph{Frostman.} By Frostman's lemma there is a measure \(\nu_j\) on \(K_j\) with \(\nu_j(B(y,t))\le t^{s}\) for all \(y,t\), and \(m_j:=\nu_j(K_j)\ge c_M\mathcal H^s_\infty(K_j)\). Note that \(m_j\le4^s\) and that \(\nu_j\) has no atoms.

\emph{A family of curves.} For \(y\in K_j\) and \(x\in\R\) with \(|x-\Re y|\le\Im y\), let \(\sigma_{y,x}\) be the open segment from \(x\) to \(y\). It belongs to \(\Gamma(\R,K;S)\) and lies in \(R_j\), since \(\Im y<\pi<4\). Let \(\Gamma_j\) be the family of these segments, and \(\mathrm{cone}(y)\) their union.

\emph{Lower bound for \(\modu\Gamma_j\).} Let \(\varrho\ge0\) be admissible for \(\Gamma_j\). In polar coordinates \((t,\varphi)\) at \(y\), with \(\varphi\in(-\frac\pi4,\frac\pi4)\) the angle from the downward vertical, we have \(x=\Re y+\Im y\tan\varphi\) and
\[
 1\le\frac1{2\Im y}\int_{|x-\Re y|\le\Im y}\Bigl(\int_{\sigma_{y,x}}\varrho\,|dw|\Bigr)dx
 =\int_{\mathrm{cone}(y)}\varrho(u)\,\frac{\sec^2\varphi}{2|u-y|}\,dA(u)\le\int_{\mathrm{cone}(y)}\frac{\varrho(u)}{|u-y|}\,dA(u).
\]
Integrating in \(\nu_j(dy)\) gives \(m_j\le\int\varrho\,\Phi_j\,dA\) with \(\Phi_j(u)=\int\mathbf 1_{\{u\in\mathrm{cone}(y)\}}|u-y|^{-1}\nu_j(dy)\), so \(\int\varrho^2\ge m_j^2/\int\Phi_j^2\) by the Cauchy--Schwarz inequality. For \(y,y'\in K_j\) we have \(\delta=|y-y'|<4\) and \(\mathrm{cone}(y)\subset B(y,5)\), and
\[
 \int_{B(y,5)}\frac{dA(u)}{|u-y|\,|u-y'|}\le2\pi+2\pi+\int_{\delta/2<|u-y|<5}\frac{3\,dA(u)}{|u-y|^2}=4\pi+6\pi\log\frac{10}\delta .
\]
Here the regions \(|u-y|<\delta/2\) and \(|u-y'|<\delta/2\) contribute at most \(2\pi\) each, and elsewhere \(|u-y'|\ge|u-y|/3\). Also
\[
\begin{aligned}
 \int\log\frac{10}{|y-y'|}\,\nu_j(dy')&=\int_0^\infty\nu_j\bigl(B(y,10e^{-u})\bigr)\,du\le\int_0^\infty\min(m_j,10^se^{-su})\,du\\
 &=\frac{m_j}s\Bigl(1+s\log10+\log\frac1{m_j}\Bigr).
\end{aligned}
\]
Since \(\frac23s+1+s\log10<5\) for \(s\le1\), it follows that \(\int\Phi_j^2\le\frac{6\pi m_j^2}{s}u_j\) with \(u_j:=5+\log\frac1{m_j}>1\), and
\[
 \modu\Gamma_j\ge\frac{s}{6\pi\,u_j}\qquad(m_j>0).
\]

\emph{Summation.} For \(j\) in one residue class modulo \(9\), the sets \(R_j\) are disjoint and carry the families \(\Gamma_j\subset\Gamma(\R,K;S)\), so \(\sum_{j\equiv i}\modu\Gamma_j\le\mu\). With \(\mu'=6\pi\mu/s\le1\) this gives \(\sum_{j\equiv i}u_j^{-1}\le\mu'\). So each \(u_j\ge1/\mu'\ge1\), and since \(ue^{-u}\) decreases on \([1,\infty)\), \(e^{-u_j}\le e^{-1/\mu'}/(\mu'u_j)\). Hence \(\sum_{j\equiv i}e^{-u_j}\le e^{-1/\mu'}\), and
\[
 \sum_jm_j=e^5\sum_je^{-u_j}\le9e^5e^{-s/(6\pi\mu)}.
\]

\emph{Cover.} For each of the finitely many \(j\) with \(K_j\ne\emptyset\), take a cover of \(K_j\) by sets \(E_i\) meeting \(K_j\) with \(\sum\diam(E_i)^s\le m_j/c_M+\epsilon_j\). Replace \(E_i\) by a disc of radius \(2\diam(E_i)\) centred in \(E_i\cap K\) if \(\diam(E_i)\le\frac1{80}\) (by an arbitrarily small disc if \(E_i\) is a point), and otherwise by at most \(n_0\) discs of radius \(\frac1{40}\) centred in \(K_j\), where \(n_0\) is absolute since \(\diam K_j<4\). In both cases the cost is at most \(2n_0\diam(E_i)^s\). Summing over \(j\) and choosing the \(\epsilon_j\) small gives the claim with \(C_3=18n_0e^5/c_M\).
\end{proof}

\subsection{Proof of Proposition~\ref{prop:C}}

Let \(\psi:D\to\HH\) be conformal with \(\psi(a)=0\) and \(\psi(b)=\infty\). It extends analytically across \(I\), by reflection, and maps \(I\) onto \((0,\infty)\) or \((-\infty,0)\). By the reflection symmetry of \(\SLE\) we may assume \((0,\infty)\). By definition, \(\tilde\eta=\psi(\eta)\) is a chordal \(\SLE_\kappa\) in \(\HH\) from \(0\) to \(\infty\). The set \(A'=\psi(D\setminus B(a,R))\) is relatively closed in \(\HH\). Write it as an increasing union of compact sets \(K'_n\). The event in question is the increasing union of the events \(\{\tilde\eta\cap K'_n\ne\emptyset\}\), so it suffices to bound \(\PP[\tilde\eta\cap K'\ne\emptyset]\) for compact \(K'\subset A'\), uniformly in \(K'\).
\begin{itemize}
\item A curve in \(\HH\) that joins \((0,\infty)\) to \(K'\) is mapped by \(\psi^{-1}\) to a curve in \(D\) that joins a point of \(I\subset\overline B(a,d)\) to a point outside \(B(a,R)\). It contains a crossing of the annulus \(\{d<|w-a|<R\}\). So the modulus of this family is at most \(\mu:=2\pi/\log(R/d)\).
\item The map \(w\mapsto\log w\) is a conformal map of \(\HH\) onto \(S=\R\times(0,\pi)\) that takes \((0,\infty)\) to the bottom line. The set \(K=\log K'\) is compact in \(S\), and \(\modu\Gamma(\R,K;S)\le\mu\).
\item If \(\mu\le s/(6\pi)\), Lemma~\ref{lem:PT} gives discs \(B(w_i,r_i)\) with \(w_i\in S\) and \(r_i\le\frac1{40}\), covering \(K\), with \(\sum_ir_i^s\le C_3e^{-s/(6\pi\mu)}+\epsilon\). Since \(|e^u-1|\le|u|e^{|u|}\), we have \(\exp(B(w_i,r_i))\subset B(e^{w_i},1.03\,r_i|e^{w_i}|)\), and \(1.03\,r_i\le\frac1{32}\). By Lemma~\ref{lem:OP},
\[
 \PP[\tilde\eta\cap K'\ne\emptyset]\le\sum_iC_1(1.03\,r_i)^s\le2C_1\bigl(C_3e^{-s/(6\pi\mu)}+\epsilon\bigr),
\]
and \(e^{-s/(6\pi\mu)}=(d/R)^{s/(12\pi^2)}=(d/R)^{\theta_0}\).
Let \(\epsilon\to0\).
\item If \(\mu>s/(6\pi)\), then \((d/R)^{\theta_0}=e^{-s/(6\pi\mu)}>e^{-1}\), and the bound holds with any \(C_4\ge e\).
\end{itemize}
This proves Proposition~\ref{prop:C} with \(C_4=\max(e,2C_1C_3)\), which depends only on \(\kappa\). \qed

\subsection{Proof of Lemma~\ref{lem:AP}}

Let \(I_k\) be a shortest free arc and \(d=m(z)\). We may assume \(d<1/2\), since otherwise the bound holds with \(C_0\ge2\). Then \(I_k\subset\overline B(a_k,d)\). Condition on the two other curves. The curve \(\eta_k\) is a chordal \(\SLE_\kappa\) from \(a_k\) to \(b_k\) in the component \(\Omega_k\) of the complement of the other two curves that has \(a_k,b_k\) on its boundary. The other two curves are compact and do not meet \(\overline I_k\) (Lemma~\ref{lem:marks}), so \(\Omega_k\) and \(\D\) coincide near every point of \(I_k\). The boundary of \(\Omega_k\) is locally connected, as a complementary component of a locally connected continuum. If \(\eta_k\) meets \(\overline B(0,\frac18)\) at some time, then at nearby times it is at points of \(\Omega_k\cap B(0,\frac14)\), since the set of times at which a chordal \(\SLE\) is on the boundary of its domain has empty interior. Moreover \(B(0,\frac14)\cap B(a_k,\frac34)=\emptyset\). Proposition~\ref{prop:C} with \(R=\frac34\) gives
\[
 \PP_z\bigl[\eta_k\cap\overline B(0,\tfrac18)\ne\emptyset\bigm|\text{the other two curves}\bigr]\le C_4\Bigl(\frac{4d}3\Bigr)^{\theta_0}.
\]
Taking expectations, \(f(z,r)\le f(z,\frac18)\le C_4(4/3)^{\theta_0}m(z)^{\theta_0}\) for \(r\le\frac18\). \qed

\section{The attachment lemma}\label{sec:attachment}

This section proves Lemma~\ref{lem:E6}. Throughout, \(\phi\) is the critical FK-Ising measure on \(\Z^2\), \(\sigma=(1,0,1,0,1,0)\), and colour \(1\) means primal-open and colour \(0\) dual-open. All geometry is in lattice units. We allow changes of a bounded number of lattice spacings in the sizes of boxes and rectangles and in the conventions for primal and dual endpoints. The separations in the construction are of order \(r\) or \(R\) with positive constants, so they persist for large \(r\).

\subsection{Inputs}

We use the following estimates of Duminil-Copin, Manolescu and Tassion for \(1\le q<4\), stated here at \(q=2\).
\begin{itemize}
\item \emph{Crossings} \cite[Theorem~1.2, p.~4]{dmt}. For every \(M>0\) there is \(c_{\rm RSW}(M)>0\) such that for every discrete quad \((\Omega,a,b,c,d)\) with extremal distance \(\ell_\Omega[(ab),(cd)]\le M\) and every boundary condition \(\xi\), \(\phi^\xi_\Omega[(ab)\leftrightarrow(cd)]\ge c_{\rm RSW}(M)\). The second item of that theorem, applied to the other pair of sides, gives the same bound for dual crossings. At \(q=2\) this is also \cite[Theorem~1.1]{cdch}.
\item \emph{Circuits} \cite[(1.2), p.~6]{dmt}. There is \(c_{\rm cir}>0\) such that for every domain \(\Omega\) and every box \(B=\Lambda_\rho(x)\) with \(\overline B=\Lambda_{2\rho}(x)\subset\Omega\), the free measure \(\phi^0_\Omega\) gives probability at least \(c_{\rm cir}\) to an open circuit surrounding \(B\) inside \(\overline B\).
\item \emph{Mixing} \cite[(2.4), p.~11]{dmt}. There is \(c_{\rm mix}>0\) such that for every \(\rho\ge1\), every domain \(\Omega\supset\Lambda_\rho\), every boundary condition \(\xi\) on \(\Omega\) and every event \(A\) depending on the edges in \(\Lambda_{\rho/2}\), \(c_{\rm mix}\phi^0_\Omega[A]\le\phi^\xi_\Omega[A]\le c_{\rm mix}^{-1}\phi^0_\Omega[A]\).
\end{itemize}

\subsection{Flower domains}

Let \(F_\ws\) be the inner flower domain explored from \(\Lambda_{2r}\) to \(\Lambda_r\), and \(F_\wo\) the outer flower domain explored from \(\Lambda_{R/2}\) to \(\Lambda_R\) \cite[Definition~3.1 and the Example after it, pp.~23--24]{dcm}, \cite[Section~5.2, pp.~18--19]{gmm}. The domain \(F_\ws\) is obtained by exploring the interfaces of \(\Ann(r,2r)\) that start on \(\partial\Lambda_{2r}\) and keeping the unexplored component that contains \(\Lambda_r\). The domain \(F_\wo\) is obtained by exploring the interfaces of \(\Ann(R/2,R)\) that start on \(\partial\Lambda_{R/2}\) and keeping the component that contains the exterior of \(\Lambda_R\). As in \cite{dcm}, a flower domain is identified with the graph formed by the edges strictly inside it, together with the edges on its dual petals. We use the following properties.
\begin{itemize}
\item[(F1)] \(\Lambda_r\subset F_\ws\subset\Lambda_{2r}\) and \(\Lambda_R^c\subset F_\wo\subset\Lambda_{R/2}^c\). The boundary of \(F_\ws\) is a closed chain of \emph{petals}, alternately primal (a path of open edges) and dual (a path of dual-open edges). Consecutive petals share an endpoint, the endpoints lie on \(\partial\Lambda_r\), and distinct petals meet only at shared endpoints. The same holds for \(F_\wo\), with endpoints on \(\partial\Lambda_R\).
\item[(F2)] The pair \((F_\ws,F_\wo)\) is determined by the explored edges, which lie in \(\Ann(r,2r)\cup\Ann(R/2,R)\) and outside \(F_\ws\cup F_\wo\). Write \(E_{\rm exp}\) for the set of edges of \(\Lambda_R\) outside \(F_\ws\cup F_\wo\), and \(\omega_{\rm exp}\) for the configuration on them. Given \(\omega_{\rm exp}\) and any configuration on the other edges outside \(F_\ws\), the law inside \(F_\ws\) is an FK measure with boundary conditions \emph{coherent} with \(F_\ws\) \cite[Definition~3.1]{dcm}: the vertices of each primal petal are wired together, and the vertices along a dual petal are wired to nothing through that petal. Indeed, the vertices of a dual petal belong to \(F_\ws\), and the closed edges \(e=xy\) with \(y\notin F_\ws\), whose duals form the petal, are explored. The same holds for \(F_\wo\), inside \(D_N\) and with the boundary conditions of \(D_N\) on \(\partial D_N\).
\item[(F3)] The domain \(F_\ws\) is \(\eta\)-well-separated if it has at least two petals and any two distinct petal endpoints are at distance greater than \(\eta r\). For \(F_\wo\) the condition is distance greater than \(\eta'R\).
\end{itemize}

\emph{Bases and pockets.} For a petal \(P\) of \(F_\ws\) with endpoints \(a,b\), its \emph{base} \(\beta_P\) is the arc of \(\partial\Lambda_r\) between \(a\) and \(b\) that contains no other petal endpoint. Each petal \(P\) is a crosscut of the closed exterior of \(\Lambda_r\) with both ends on \(\partial\Lambda_r\). It cuts off a bounded pocket, bounded by \(P\) and one of the two arcs of \(\partial\Lambda_r\) between its endpoints. This arc is \(\beta_P\). Indeed, suppose that it carried other petal endpoints. Then every other petal would lie in the pocket. The other side of \(P\) would then meet \(\Lambda_r\) along the other arc, contain no point of \(\partial F_\ws\), and reach \(\partial\Lambda_{2r}\). This contradicts \(F_\ws\subset\Lambda_{2r}\), which holds because the explored interfaces start at every point of \(\partial\Lambda_{2r}\). Write \(U_P\) for the pocket of \(P\). It follows that the pockets of distinct petals are disjoint, that \(F_\ws\setminus\Lambda_r\) is the union of the pockets, and that no other petal meets the interior of \(\beta_P\). A petal can touch \(\partial\Lambda_r\) away from its endpoints only along its own base.

For \(F_\wo\), the petals are crosscuts of the square \(\Lambda_R\), and the same conclusions hold, with \(U_P\subset\Lambda_R\) bounded by \(P\) and \(\beta_P\subset\partial\Lambda_R\). Here the argument is direct: if another petal \(P'\) met the interior of \(\beta_P\), then \(P\) and a sub-arc of \(P'\) would be crosscuts of \(\Lambda_R\) with interlaced endpoints, so they would cross. On an \(\eta\)-well-separated flower domain every base has length greater than \(\eta r\) (respectively \(\eta'R\)).

\subsection{The separated event}

Let \(S=A^{\eta,\eta'}_\sigma(r,R)\) be the separated arm event of \cite[Definition~7, p.~19]{gmm}: the domains \(F_\ws\) and \(F_\wo\) are \(\eta\)- and \(\eta'\)-well-separated, and \(A_6(r,R)\) can be realized by arms connecting distinct petals of \(F_\ws\) to distinct petals of \(F_\wo\), each arm attached to petals of its own colour. The paper \cite{gmm} works with paths of cells. Bond percolation is the cell colouring in which vertex cells are open, face cells closed, and edge cells take the state of the edge \cite[p.~4]{gmm}, \cite[Section~5.1, p.~17]{gmm}. So open and closed cell paths are primal-open and dual-open paths, and the crossings of \cite{gmm} differ from ours by a bounded change of the radii. The flower domains of \cite[Section~5.2]{gmm} agree with those of \cite{dcm} at the level of the explored edges.

\begin{lemma}[What \(S\) is]\label{lem:S}
Let \(R\ge4r\). On \(A_6(r,R)\) both flower domains exist, and there are six distinct petals \(P^\ws_1,\dots,P^\ws_6\) of \(F_\ws\) and six distinct petals \(P^\wo_1,\dots,P^\wo_6\) of \(F_\wo\), each family in counterclockwise order, with \(P^\ws_k\) and \(P^\wo_k\) of colour \(\sigma_k\), and disjoint paths \(\gamma_1,\dots,\gamma_6\) in \(E_{\rm exp}\) such that \(\gamma_k\) has colour \(\sigma_k\), joins \(P^\ws_k\) to \(P^\wo_k\), and meets \(\overline F_\ws\cup\overline F_\wo\) only at its two endpoints.

Conversely, there is an absolute constant \(C_{\rm p}\) such that for \(R\ge4r+C_{\rm p}\), paths \(\gamma_k\) as above, extended along their petals to petal endpoints on \(\partial\Lambda_r\) and \(\partial\Lambda_R\), are six disjoint alternating arms. Consequently, for \(R\ge4r+C_{\rm p}\),
\[
 S=A_6(r,R)\cap\{F_\ws\ \eta\text{-well-separated}\}\cap\{F_\wo\ \eta'\text{-well-separated}\},
\]
and \(S\) is measurable with respect to \(\omega_{\rm exp}\).
\end{lemma}

\begin{proof}
Six alternating arms cross \(\Ann(r,2r)\) and \(\Ann(R/2,R)\), so at least six interfaces cross each of these annuli, and both flower domains exist.

Let \(a\) be a primal arm, run from \(\partial\Lambda_r\) to \(\partial\Lambda_R\). Let \(v\) be the last vertex of \(a\) in \(\overline F_\ws\), and \(v'\) the first later vertex in \(\overline F_\wo\). An open path cannot leave \(F_\ws\) across a dual petal, whose crossing edges are closed, so \(v\) lies on a primal petal; likewise \(v'\). The piece of \(a\) between \(v\) and \(v'\) uses explored edges only, and by the choice of \(v\) and \(v'\) it meets \(\overline F_\ws\cup\overline F_\wo\) only at \(v\) and \(v'\). Dual arms are treated in the same way, with dual petals.

Two primal arms \(a,a'\) are separated in \(\Ann(r,R)\) by the dual arms adjacent to them: with three primal and three dual arms in alternating order, every pair of arms of the same colour has an arm of the opposite colour on each side. If the pieces of \(a\) and \(a'\) ended on the same primal petal of \(F_\ws\), then that petal, an open path inside \(\Ann(r,2r)\), together with the pieces would join \(a\) to \(a'\) by an open path inside \(\Ann(r,R)\). Restricted to the sector between them, this path would cross a dual arm, which is impossible. So the three primal pieces end on three distinct primal petals. The same holds for dual pieces and for \(F_\wo\). The cyclic order is preserved by disjoint crossings of the region between \(\partial F_\ws\) and \(\partial F_\wo\).

Conversely, let \(R\ge4r+C_{\rm p}\), with \(C_{\rm p}\) such that the petals of \(F_\ws\), which lie in \(\Lambda_{2r}\), are disjoint from those of \(F_\wo\). Extend paths \(\gamma_k\) as in the statement along their petals to petal endpoints. Distinct petals of the same colour are disjoint, \(P^\ws_k\cap P^\wo_l=\emptyset\), and the paths meet the flower domains only at their endpoints, so the extensions are disjoint. They are six alternating arms. Thus, given the two flower domains, \(A_6(r,R)\) is the event that such paths exist in \(E_{\rm exp}\). This gives the displayed identity, under either reading of ``arms connecting distinct petals'' in \cite[Definition~7]{gmm}, and the measurability.
\end{proof}

By \cite[Theorem~8, p.~19]{gmm}, third item, for sufficiently small \(\eta,\eta'>0\) there is \(c>0\) such that \(\phi[S\mid A_6(r,R),\omega_{\rm mid}]\ge c\) for every configuration \(\omega_{\rm mid}\) on \(\Ann(2r,R/2)\) of positive probability, for all \(R\ge4r\). Averaging over \(\omega_{\rm mid}\) gives, for \(R\ge4r\) and \(r\ge r_0\),
\begin{equation}\label{eq:sep}
 \phi[S]\ge c_{\rm sep}\,\pi_6(r,R).
\end{equation}
No lower bound on \(r\) is printed in \cite[Theorem~8]{gmm}. Since the crossing estimates of \cite[Proposition~6]{gmm} are stated for large scales, we take \(r\ge r_0\) with \(r_0\) large as a precaution. This costs nothing, since Lemma~\ref{lem:E6} assumes \(r\ge r_0\).

\subsection{Parameters and transfer to \texorpdfstring{\(D_N\)}{DN}}

Fix \(\eta,\eta'>0\) small enough for \cite[Theorem~8]{gmm} with this \(\sigma\), put \(\epsilon_1=\min(\eta,\eta')/50\), and take \(r_0\) large enough for the crossing estimates at scale \(\epsilon_1r_0\), for the threshold \(r_6\), and for \(32r\ge4r+C_{\rm p}\) when \(r\ge r_0\). Let \(N\), \(R=\lfloor LN\rfloor\) and \(r_0\le r\le R/32\) be as in Lemma~\ref{lem:E6}. By Lemma~\ref{lem:S}, on \(S\) we may fix, by a rule depending on \(\omega_{\rm exp}\) only, petals \(P^\ws_k,P^\wo_k\) and paths \(\gamma_k\) as in that lemma. Odd \(k\) are primal and even \(k\) dual.

Since \(L<1/32\), \(\Lambda_{4R}\subset D_N\) for large \(N\), and \(S\) depends only on edges of \(\Lambda_{R+1}\subset\Lambda_{2R}\). The mixing property with \(\rho=4R\), applied in \(D_N\) and, through the DLR equations, to \(\phi\), gives for every boundary condition on \(D_N\)
\begin{equation}\label{eq:mix}
 \phi_{D_N}[S]\ge c_{\rm mix}^2\,\phi[S].
\end{equation}

\subsection{The zone lemma}

A \emph{channel} is a closed polygonal region \(T\): the \(\epsilon_1\rho\)-neighbourhood of a polygonal line, continued in the case of the outer channels by a corridor to \(\partial D_N\). It has two marked ends, the \emph{entrance} \(s_0\) and the \emph{exit} \(s_1\). A \emph{crossing} of \(T\) of colour \(c\) is a path of colour \(c\) in \(T\) from \(s_0\) to \(s_1\). We regard a channel as the discrete quad enclosed by a lattice loop approximating it, with marked sides \(s_0\) and \(s_1\). The following lemma makes explicit the domination argument in the proof sketch of \cite[Lemma~10, p.~20]{gmm}.

\begin{lemma}[Zones]\label{lem:Z-zone}
Let \(F\) be \(F_\ws\) with \(\rho=r\), or \(F_\wo\) with \(\rho=R\). Let \(P\) be a petal of \(F\) of colour \(c\), and \(T\) a channel such that
\begin{itemize}
\item[(a)] \(T\cap\partial\Lambda_\rho\) lies in the interior of the base \(\beta_P\);
\item[(b)] for \(F_\ws\): \(s_0\cap\Lambda_{2r}=\emptyset\) and \(s_1\subset\Lambda_r\); for \(F_\wo\): \(s_0\subset\Lambda_{R/2}\) and \(s_1\) lies outside \(\Lambda_R\).
\end{itemize}
Let \(Z=Z(T,P)\) be the set of edges of \(T\) that are joined to \(s_1\) inside \(T\cap F\), and let \(E(T,P)\) be the event that \(Z\) contains a path of colour \(c\) from \(P\) to \(s_1\). Then:
\begin{enumerate}
\item Every path in \(T\cap\overline F\) from \(s_1\) to \(\partial F\) first meets \(\partial F\) on \(P\). So \(Z\) consists of unexplored edges, and inside \(T\) the set \(Z\) is bordered by \(P\) only: a vertex of \(Z\) incident to an edge of \(T\setminus Z\) is a vertex of \(P\) if \(c=1\), and that edge is crossed by \(P\) if \(c=0\).
\item Every crossing of \(T\) of colour \(c\) contains a path of colour \(c\) in \(Z\) from \(P\) to \(s_1\).
\item Conditionally on all edges outside \(Z\), on the event that \(F\) and \(P\) are as given,
\[
 \PP\bigl[E(T,P)\bigm|\text{edges outside }Z\bigr]\ge\phi^{b}_{T}\bigl[T\text{ has a crossing of colour }c\bigr],
\]
where \(b\) is the free boundary condition on \(T\) if \(c=1\), and the wired boundary condition on all of \(\partial T\) if \(c=0\).
\end{enumerate}
\end{lemma}

\begin{proof}
Take \(F=F_\ws\); the other case is the same with inside and outside exchanged.

1. A path from \(s_1\subset\Lambda_r\) that stays in \(T\cap\overline F\) can leave \(\Lambda_r\) only through \(T\cap\partial\Lambda_r\), which lies in the interior of \(\beta_P\) by (a). It then enters the pocket \(U_P\), and it can come back to \(\Lambda_r\) only through \(\beta_P\). The part of \(\partial F\) on the boundary of \(U_P\) is \(P\). So the path first meets \(\partial F\) on \(P\). The rest of item~1 follows from the definition of \(Z\).

2. A crossing starts at \(s_0\), which lies outside \(\overline F\) by (b) and (F1), and it ends at \(s_1\subset F\). Let \(y\) be its last point on \(\partial F\). After \(y\) the crossing stays in \(F\cap T\) and reaches \(s_1\), so that part lies in \(Z\), and \(y\in P\) by item~1 read backwards. Two lattice paths of the same colour that cross share a vertex, a dual vertex if \(c=0\).

3. Let \(c=1\). The event \(E(T,P)\) is increasing and depends only on the edges of \(Z\). By (F2) and item~1, the true conditional law on \(Z\) is an FK measure whose boundary condition wires together all vertices of \(P\) in \(Z\). Under \(\phi^0_T\), conditionally on any configuration on \(T\setminus Z\), the law on \(Z\) is an FK measure whose boundary condition is free on \(\partial T\) and wires vertices of \(Z\) only through \(T\setminus Z\), hence only among vertices of \(P\), by item~1. So the true boundary partition is coarser, and the true conditional law dominates this one \cite[(4.1), p.~21]{bpw}. Averaging, and using item~2,
\(\PP[E(T,P)\mid\cdot]\ge\phi^0_T[E(T,P)]\ge\phi^0_T[\text{open crossing}]\).
For \(c=0\) exchange the roles. The event \(E(T,P)\) is decreasing. In the true law, the vertices of \(Z\) along the dual petal are wired to nothing through the petal, so they are singletons in the true boundary partition. The wired boundary condition on all of \(\partial T\) is coarser, whatever the configuration on \(T\setminus Z\), and the decreasing event is favoured by the true law.
\end{proof}

For a channel of extremal distance at most \(M\), both crossing probabilities in item~3 are at least \(c_{\rm RSW}(M)\) for every boundary condition. The dual crossing for an outer channel ending on a free arc still ends at the dual vertices facing \(s_1\subset A_k\).

\subsection{Channels}

\emph{Inner channels, for the primal arms only.} Let \(k\in\{1,3,5\}\) and \(\beta=\beta_{P^\ws_k}\), of length greater than \(\eta r\). Let \(\cZ_r\subset\partial\Lambda_r\) be the set of points at arc length a multiple of \(\epsilon_1r\) from a fixed corner. Choose \(z_k\in\cZ_r\cap\beta\) at distance at least \(4\epsilon_1r\), along \(\partial\Lambda_r\), from the two endpoints of \(\beta\) and from the corners of \(\Lambda_r\). Such a point exists: removing these neighbourhoods, of total length at most \(2\cdot4\epsilon_1r+4\cdot8\epsilon_1r=40\epsilon_1r\), from \(\beta\) leaves at most five intervals of total length at least \((\eta-40\epsilon_1)r\ge10\epsilon_1r\), so one of them has length at least \(2\epsilon_1r\) and contains a point of \(\cZ_r\).
\begin{itemize}
\item Let \(T^\ws_k\) be the \(\epsilon_1r\)-neighbourhood of the polygonal line \(z_k+2r\,n_k\to z_k\to0\), where \(n_k\) is the outward normal of the side of \(\Lambda_r\) that contains \(z_k\). Its entrance is the end at \(z_k+2rn_k\), and its exit is the end at \(0\).
\item Condition (a) holds. The first segment is normal to the side at \(z_k\). The second lies in \(\Lambda_r\) and makes an angle at least \(\pi/4\) with that side, so its neighbourhood meets that side within \(\sqrt2\epsilon_1r\) of \(z_k\), and its distance to the other sides is at least \(4\epsilon_1r\).
\item Condition (b) holds: the entrance has sup-norm at least \((3-\epsilon_1)r>2r\), and the exit lies in \(\Lambda_{2\epsilon_1r}\).
\item The extremal distance of \(T^\ws_k\) is bounded in terms of \(\epsilon_1\).
\end{itemize}
Let \(O\) be the event that \(\Ann(r/8,r/4)\) contains an open circuit around \(\Lambda_{r/8}\). A path from \(P^\ws_k\), which lies outside the interior of \(\Lambda_r\), to the exit of \(T^\ws_k\), which lies inside \(\Lambda_{r/8}\), meets such a circuit.

\emph{Outer channels, for all six arms.} Let \(k\in\{1,\dots,6\}\) and \(\beta=\beta_{P^\wo_k}\), of length greater than \(\eta'R\). Choose \(z'_k\in\cZ_R\cap\beta\) in the same way, at distance at least \(4\epsilon_1R\) from the endpoints of \(\beta\) and from the corners, and let \(n'_k\) be the outward normal at \(z'_k\).
\begin{itemize}
\item For each of the finitely many six-tuples \((z'_1,\dots,z'_6)\in\cZ_R^6\) in counterclockwise order with mutual distances at least \(4\epsilon_1R\), fix once and for all polygonal corridors \(K_1,\dots,K_6\). The corridor \(K_k\) runs from \(e_k=z'_k+8\epsilon_1R\,n'_k\) to a compact subarc of the interior of \(A_k\), inside \(N\overline\D\setminus\Lambda_{(1+6\epsilon_1)R}\). The six lines \([z'_k,e_k]\cup K_k\) are pairwise at distance at least \(3\epsilon_1R\), and each corridor is at distance at least \(3\epsilon_1R\) from its own non-adjacent parts. So their \(\epsilon_1R\)-neighbourhoods are disjoint, and each is simply connected. Such corridors exist because the stubs \([z'_k,e_k]\) are at least \(4\epsilon_1R\) apart, the points \(e_k\) lie on \(\partial\Lambda_{(1+8\epsilon_1)R}\) in counterclockwise order, and the arcs \(A_1,\dots,A_6\) are in the same cyclic order: route the corridors one at a time in the annulus \(N\D\setminus\Lambda_{(1+6\epsilon_1)R}\), cutting along each corridor already drawn. In units of \(N\) there are finitely many configurations, since \(R=\lfloor LN\rfloor\). All constants below depend on \((\epsilon_1,L,x)\) only.
\item Let \(T^\wo_k\) be the \(\epsilon_1R\)-neighbourhood of the polygonal line \(z'_k/4\to z'_k\to e_k\) followed by \(K_k\), intersected with \(D_N\). Its entrance is the end at \(z'_k/4\), and its exit is the piece of \(A_k\) at the end of \(K_k\).
\item Conditions (a) and (b) hold as before. The first segment lies in \(\Lambda_R\) and meets \(\partial\Lambda_R\) at \(z'_k\) at an angle at least \(\pi/4\), and the entrance lies in \(\Lambda_{R/4+2\epsilon_1R}\subset\Lambda_{R/2}\).
\item The part of the \(\epsilon_1R\)-neighbourhood of the radial segment \(z'_k/4\to z'_k\) that lies outside \(\Lambda_R\) is within \((1+\sqrt2)\epsilon_1R\) of \(z'_k\). It is at distance at least \(4\epsilon_1R-(1+\sqrt2)\epsilon_1R-\epsilon_1R>0\) from the other channels. So the channels are pairwise disjoint outside \(\Lambda_R\).
\item The extremal distances are bounded uniformly in \(N\ge N_0\) and in the six-tuple. The last piece is a discrete quad with one side on \(A_k\), as for the terminal quadrilaterals in \cite[Section~3]{fourarm}. Only finitely many shapes occur in units of \(R\).
\item At a wired arc, an open path that reaches the arc joins the boundary cluster. At a free arc, a dual-open path that reaches the arc joins the dual boundary cluster.
\end{itemize}

\emph{Disjointness.} Let \(Z^\wo_k:=Z(T^\wo_k,P^\wo_k)\). By Lemma~\ref{lem:Z-zone}, item~1, \(Z^\wo_k\cap\Lambda_R\subset U_{P^\wo_k}\), and the rest of \(Z^\wo_k\) lies in the part of \(T^\wo_k\) outside \(\Lambda_R\). The pockets of distinct petals are disjoint, and outside \(\Lambda_R\) the channels are pairwise disjoint. So the six outer zones are pairwise disjoint. The inner zones \(Z^\ws_k:=Z(T^\ws_k,P^\ws_k)\) and the annulus of \(O\) lie in \(F_\ws\), disjoint from all outer zones. The inner zones may overlap one another, but they carry increasing events only.

\subsection{Gluing}

Work under \(\phi_{D_N}\), on \(S\). Put
\[
 C_P=O\cap\bigcap_{k\ \rm odd}\bigl(E(T^\ws_k,P^\ws_k)\cap E(T^\wo_k,P^\wo_k)\bigr),\qquad
 C_D=\bigcap_{k\ \rm even}E(T^\wo_k,P^\wo_k),\qquad
 S_6=S\cap C_P\cap C_D,
\]
and \(B_D=Z^\wo_2\cup Z^\wo_4\cup Z^\wo_6\).
\begin{itemize}
\item \emph{Dual events.} Decompose over the values of \(\omega_{\rm exp}\); each zone, petal and channel is then a fixed set. The event \(S\) is \(\omega_{\rm exp}\)-measurable (Lemma~\ref{lem:S}), and the zones consist of unexplored edges. Condition in turn on everything outside \(Z^\wo_6\), then outside \(Z^\wo_4\), then outside \(Z^\wo_2\). Lemma~\ref{lem:Z-zone} gives \(\phi_{D_N}[S\cap C_D]\ge c_{\rm RSW}^3\,\phi_{D_N}[S]\). No FKG inequality is used here, only that the three zones are disjoint and that each bound is uniform in what lies outside its zone. This matters because \(S\) is not monotone.
\item \emph{Primal events.} Condition on \(\omega_{\rm exp}\) and on the edges of \(B_D\). The remaining unexplored edges carry an FK measure with some boundary condition, so the FKG inequality applies to the seven increasing events in \(C_P\). Each event \(E(\cdot,\cdot)\) has conditional probability at least \(c_{\rm RSW}\), by Lemma~\ref{lem:Z-zone} and the tower property, since the \(\sigma\)-algebra of the edges outside its zone contains that of \((\omega_{\rm exp},\omega_{B_D})\). The event \(O\) has conditional probability at least \(c_{\rm cir}\): the box \(\Lambda_{r/2}\) lies in \(F_\ws\), the conditional law on its edges dominates \(\phi^0_{\Lambda_{r/2}}\), and the circuit estimate applies with \(\Omega=\Lambda_{r/2}\), \(B=\Lambda_{r/8}\) and \(\overline B=\Lambda_{r/4}\). Hence \(\phi_{D_N}[C_P\mid\omega_{\rm exp},\omega_{B_D}]\ge c_{\rm cir}c_{\rm RSW}^6\).
\item \emph{Conclusion.} The event \(S\cap C_D\) is measurable with respect to \((\omega_{\rm exp},\omega_{B_D})\). With \eqref{eq:sep} and \eqref{eq:mix},
\begin{equation}\label{eq:glue}
 \phi_{D_N}[S_6]\ge c_{\rm cir}c_{\rm RSW}^{9}\,\phi_{D_N}[S]\ge c_6\,\pi_6(r,R),\qquad
 c_6=c_{\rm cir}c_{\rm RSW}^{9}c_{\rm mix}^2c_{\rm sep}.
\end{equation}
The constant is uniform in \(N\), \(r\) and the external wiring, and depends on \((\epsilon_1,L,x)\) through the finite family of corridors.
\end{itemize}
The central gluing (inside \(F_\ws\)) and the six-arc attachment (inside \(F_\wo\)) use unexplored edges of two different regions, and the paths \(\gamma_k\) use explored edges only. So neither surgery can destroy an arm or the other surgery. The two surgeries are not independent, since the boundary conditions of \(F_\ws\) and \(F_\wo\) are linked through \(\omega_{\rm exp}\). This is why the bounds are taken uniformly in the outside configuration. The order of the two surgeries is irrelevant.

\subsection{What \texorpdfstring{\(S_6\)}{S6} implies}

On \(S_6\) the following hold deterministically.
\begin{enumerate}
\item[(i)] \emph{The wired arcs are connected inside \(D_N\).} For odd \(k\) there are open paths from \(A_k\) to \(P^\wo_k\) (in \(Z^\wo_k\)), along \(P^\wo_k\), along \(\gamma_k\), along \(P^\ws_k\), and from \(P^\ws_k\) to the circuit of \(O\) (in \(Z^\ws_k\)). So \(A_1,A_3,A_5\) lie in one open cluster of \(D_N\). The indexing is consistent: arms, petals and arcs are all in counterclockwise order, with odd indices primal and wired.
\item[(ii)] \emph{The pattern.} By Lemma~\ref{lem:pattern}, \(\vartheta_N=\alpha^*\).
\item[(iii)] \emph{Every interface meets \(\Lambda_{r+O(1)}\).} Let \(k\) be even, and let \(\gamma^{(k)}\) be the interface that joins the endpoints of the free arc \(A_k\). It separates \(A_k\) from \(A_{k+1}\) in \(\overline D_N\). Consider the curve that runs from \(A_k\) by the dual-open path through \(Z^\wo_k\), \(P^\wo_k\), \(\gamma_k\) and \(P^\ws_k\) to an endpoint of \(P^\ws_k\) on \(\partial\Lambda_r\); then along \(\partial\Lambda_r\) to an endpoint of \(P^\ws_{k+1}\); then by the open path through \(P^\ws_{k+1}\), \(\gamma_{k+1}\), \(P^\wo_{k+1}\) and \(Z^\wo_{k+1}\) to \(A_{k+1}\). After the medial resolution of Lemma~\ref{lem:pattern}, the interface crosses neither the dual-open part nor the open part of this curve, so it meets the part on \(\partial\Lambda_r\). This is the argument of \cite[Section~3]{fourarm}. It remains valid when an interface touches the boundary, and it does not use the disjointness of the arms.
\end{enumerate}

\begin{proof}[Proof of Lemma~\ref{lem:E6}]
By (ii) and (iii), on \(S_6\) we have \(\vartheta_N=\alpha^*\), and all three interfaces meet \(\Lambda_{r+O(1)}\subset\Lambda_{2r}\). The bound \eqref{eq:glue} concludes.
\end{proof}

\subsection{An alternative route}

\begin{remark}[An alternative route through Li's fences]\label{rem:li}
Li's fenced separation lemma \cite[Appendix~D, Lemma~D.1, pp.~165--166]{li}, applied with six arms, provides outer and also inner fences. In the four-arm case we used its outer half \cite[Section~3]{fourarm}. An alternative proof of Lemma~\ref{lem:E6} would run the four-arm attachment with six slots, and add for the three primal arms inner capture strips, inner corridors to a circuit in \(\Ann(r/8,r/4)\), and that circuit, all in the primal block of the two-block conditional FKG argument of \cite[Section~3]{fourarm}. These additions stay away from the inner fence boxes of the dual arms, so the relevant event remains increasing in the primal block. This route would avoid \cite{gmm}. It keeps the caveats of the four-arm case, where Li's lemma is used in an emended form and parts of its proof are sketched, and we have not written it out.
\end{remark}

\end{document}